\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor,enumitem}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{000000}\definecolor{charcoal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Kalai's 3\string^d conjecture: central sections, symmetric faces and the corners of the six-cube},pdfauthor={Mack Grenfell},linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{question}[theorem]{Question}
\newcommand{\R}{\mathbf R}\newcommand{\du}{^{\diamond}}
\DeclareMathOperator{\conv}{conv}\DeclareMathOperator{\relint}{relint}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\makeatletter\renewcommand\section{\@startsection{section}{1}{\z@}{-2.4ex plus -.4ex minus -.2ex}{1.1ex plus .2ex}{\normalfont\large\bfseries\color{charcoal}}}\makeatother
\begin{document}\color{ink}\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}{\fontsize{23}{27}\selectfont\bfseries\raggedright Kalai's $3^d$ conjecture:\\central sections, symmetric faces\\and the corners of the six-cube\par}\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 30 December 2026}\par}\endgroup\vspace{11pt}
\noindent\begingroup\small\textbf{Abstract.}
Kalai conjectured that every centrally symmetric $d$-polytope $P$ has at least $3^d$ nonempty faces. The conjecture would follow by induction if some central hyperplane section of $P$ always had at most a third of the faces of $P$, or if some projection along a line always did. We show that both statements are false: for every $d\ge5$ there is a simplicial centrally symmetric $d$-polytope all of whose central hyperplane sections have more than a third of its faces, and the projections of its polar behave in the same way. One has to add the faces at two opposite ends of $P$. For a symmetric face this inequality is known. We prove it for every proper face with any chosen point as centre. Using the dimension-five theorem we deduce that in a centrally symmetric $6$-polytope with fewer than $729$ faces every facet, $4$-face, $3$-face and $2$-face has at most $241$, $79$, $39$ and $19$ faces. We prove the bound $729$ for at most $20$ vertices or at most $20$ facets. For the last opposite pair we use a computer-assisted argument with triangular prisms. A separate proof works without enumeration up to $18$ vertices or facets, and at any size if every $4$-face has at most six vertices or every edge lies in at most six facets. Finally we enumerate by computer all six-dimensional convex hulls of antipodal sets of corners of the $6$-cube. The number of faces is $729$ exactly for the Hanner polytopes, $745$ exactly for the Hansen polytope of the bull graph, and larger in all other cases.\par\endgroup

\section{Introduction}
Throughout, $P\subset\R^d$ is a full-dimensional polytope with $P=-P$, and $N(P)$ is the number of its nonempty faces, including $P$. Kalai \cite{Kalai} conjectured that $N(P)\ge3^d$. Let $\kappa(d)$ be the minimum of $N$ over all centrally symmetric $d$-polytopes, with $\kappa(0)=1$. The cube shows $\kappa(d)\le3^d$, and so do all \emph{Hanner polytopes}, which are built from segments by products and free sums \cite{Hanner}.

Sanyal, Werner and Ziegler \cite{SWZ} proved $\kappa(d)=3^d$ for $d\le4$. For $d=5$ there are proofs by Kitamura \cite{Kit}, Wu and Peng \cite{WP5} and De Loera et al.\ \cite{DL}. We use the lower bound $\kappa(5)=243$ in Corollary~\ref{six} and in the reduction by rank in Section~\ref{sridges}. In higher dimensions the conjecture is known for simple and simplicial polytopes by Stanley \cite{Stanley}, for polytopes that are symmetric in all coordinate hyperplanes \cite{CP,SWi} and more generally for locally anti-blocking ones \cite{SWi}, for Hansen polytopes of split graphs \cite{FHSZ}, and, in dimension six, for polytopes with at most $16$ vertices or facets \cite{WP6}. For general $P$ see \cite{BP,WPexp}.

\medskip\noindent\textbf{Sections and projections.} The simplest induction would find a hyperplane $H$ through the centre with $N(P\cap H)\le\frac13N(P)$, for this gives $N(P)\ge3\kappa(d-1)$. By polarity one can also ask for a line $\R c$ such that the projection $P/\R c\subset\R^d/\R c$ has at most a third of the faces of $P$. No smaller constant than a third is possible: Wu and Peng \cite{WPH} proved that every central hyperplane section of a Hanner polytope has at least $3^{d-1}$ faces.

\begin{theorem}\label{descent}
Let $d\ge5$.
\begin{enumerate}[label=(\alph*),topsep=2pt,itemsep=1pt]
\item There is a simplicial centrally symmetric $d$-polytope $P$ with $N(P\cap H)>\frac13N(P)$ for every hyperplane $H$ through the centre.
\item There is a simple centrally symmetric $d$-polytope $Q$ with $N(Q/\R c)>\frac13N(Q)$ for every $c\ne0$.
\end{enumerate}
\end{theorem}

These are not counterexamples to Kalai's conjecture, which holds for simple and simplicial polytopes. In dimension two both statements about a third are true, since a centrally symmetric $2m$-gon has $4m+1\ge9$ faces and a segment has three. We do not know what happens in dimensions three and four. For the polytope $P$ that we use in dimension five there is a projection with far fewer than a third of the faces. So the following remains open, and a positive answer would prove Kalai's conjecture.

\begin{question}
Does every centrally symmetric polytope of dimension $d\ge2$ have a central hyperplane section or a projection along a line with at most a third of its faces?
\end{question}

\noindent\textbf{Two ends.} The induction can be repaired by counting the faces near two opposite faces as well. For a proper nonempty face $G$ of $P$ let $G\du$ be the dual face of the polar polytope $P^\circ$, so that $N(G\du)$ is the number of proper faces of $P$ that contain $G$.

\begin{theorem}\label{ends}
Let $T$ be a proper nonempty face of $P$ and let $c\in T$. Let $a_c(T)$ be the number of nonempty faces of $T$ that meet $2c-T$. Then
\[ N(P)\ \ge\ N(P/\R c)+2\,a_c(T)\,N(T\du). \]
\end{theorem}

We call $T$ \emph{symmetric} if $2c-T=T$ for some $c$, and then $a_c(T)=N(T)$. The theorem for symmetric $T$, with its consequences for polytopes with a symmetric facet or a mirror (Corollary \ref{third}), was published on 16 December 2026 in \cite{GA}. Our draft dates from 27 December, and we learned of \cite{GA} only while preparing this paper. The ingredients are older. Sanyal and Winter \cite[Section 5]{SWi} count the faces at the two ends in this way, for unconditional polytopes, and Sanyal, Werner and Ziegler \cite[Section 2]{SWZ} use the inequality for a facet in dimension three. What we add is an arbitrary point $c$. This gives information about every face, whether symmetric or not.

\begin{corollary}\label{all}
Let $T$ be a face of $P$ of dimension $j$. If $1\le j\le d-1$, then $N(P)\ge\kappa(d-1)+3\cdot2^j\,N(T\du)$. If $0\le j\le d-2$, then $N(P)\ge\kappa(d-1)+3\cdot2^{d-1-j}\,N(T)$.
\end{corollary}

\begin{corollary}\label{six}
Assume $\kappa(5)=243$. Let $P$ be a centrally symmetric $6$-polytope with $N(P)<729$. Then every facet, $4$-face, $3$-face and $2$-face of $P$ has at most $241$, $79$, $39$ and $19$ nonempty faces. In particular every $2$-face has at most nine vertices. Every vertex, edge, $2$-face and $3$-face lies in at most $241$, $79$, $39$ and $19$ proper faces.
\end{corollary}

The number $241$ is due to Wu and Peng \cite[Section 6]{WP6}, whose bounds for $4$-faces, $3$-faces and $2$-faces are $119$, $59$ and $29$. The bound for edges and $4$-faces follows from \cite{GA}.

\medskip\noindent\textbf{Corners of the six-cube.} We now turn to a computer enumeration. Call a facet $F$ of $P$ \emph{full} if $F\cup(-F)$ contains all vertices of $P$. For a graph $G$ on $d-1$ nodes the \emph{Hansen polytope} is the convex hull of the points $\pm(1,\chi_S)\in\R^d$, where $S$ runs over the independent sets of $G$ \cite{Hansen}. The \emph{bull} is a triangle with two pendant edges at different nodes.

\begin{theorem}\label{cube}
Let $V\subseteq\{-1,1\}^6$ be an antipodal set that spans $\R^6$ and let $P=\conv V$. Then $N(P)=729$ if $P$ is linearly equivalent to a Hanner polytope, $N(P)=745$ if $P$ is linearly equivalent to the Hansen polytope of the bull, and $N(P)>745$ in all other cases.
Equivalently, this holds for every centrally symmetric $6$-polytope that has six full facets with linearly independent normals.
\end{theorem}

Freij, Henze, Schmitt and Ziegler \cite[Corollary 4.10]{FHSZ} found the polytope with $745=3^6+16$ faces. The theorem contains the centrally symmetric \emph{$2$-level} polytopes of dimension six, those in which all facets are full. Bohn et al.\ \cite{Bohn} listed them, $45$ up to equivalence, and checked Kalai's bound for them. By Theorem \ref{cube} applied to $P$ and $P^\circ$, in a counterexample of dimension six the normals of the full facets span a space of dimension at most five, and the same holds for the polar.

Section \ref{prelim} collects what we need about sections. Theorem \ref{descent} is proved in Section \ref{sdescent}, Theorem \ref{ends} and its corollaries in Section \ref{sends}, and Section \ref{scube} describes the enumeration.

\medskip\noindent\textbf{Small ridges.} A ridge is a face of codimension two. Our next result uses the sharp flag theorem and toric $h$-vectors. Its proof in Section \ref{sridges} does not require an enumeration of polytopes.

\begin{theorem}\label{ridges}
Let $P$ be a centrally symmetric $6$-polytope. Then $N(P)\ge729$ if any of the following holds.
\begin{enumerate}[label=(\roman*),nosep]
\item $P$ has at most $18$ vertices or at most $18$ facets.
\item Every ridge of $P$ has at most six vertices.
\item Every edge of $P$ lies in at most six facets.
\end{enumerate}
\end{theorem}

Part (i) extends the $16$-vertex or facet bound of Wu and Peng \cite{WP6}. The rank reduction of \cite{Fiber} turns the vertex case of (i) into a special case of (ii). Indeed in a counterexample each ridge misses at least three pairs of opposite vertices. Part (iii) is dual to (ii).

\medskip\noindent\textbf{Ten opposite pairs.} The first new difficulty beyond Theorem~\ref{ridges} is a ridge with seven vertices. Its two affine relations allow quadrilaterals in the same ridge to interact.

\begin{theorem}\label{twenty}
Every centrally symmetric six-dimensional polytope with at most $20$ vertices or at most $20$ facets has at least $729$ nonempty faces.
\end{theorem}

The proof for the last pair is computer-assisted. We first show that a counterexample with ten vertex pairs must have a three-face combinatorially equivalent to a triangular prism. We then force the three edges joining the triangular bases to be parallel. This geometric condition makes a particular central section of the polar useful after all. On the section, the six inequalities coming from the prism reduce to three. The remaining count concerns five-dimensional sections of a seven-cube.

\section{Faces of sections and projections}\label{prelim}
Let $P^\circ=\{n:\langle n,x\rangle\le1\text{ for all }x\in P\}$. For a proper nonempty face $G$ of $P$ put $G\du=\{n\in P^\circ:\langle n,x\rangle=1\text{ for all }x\in G\}$. The map $G\mapsto G\du$ is an inclusion-reversing bijection onto the proper nonempty faces of $P^\circ$, and $\dim G+\dim G\du=d-1$. Hence $N(P^\circ)=N(P)$. Also $N(P\times Q)=N(P)N(Q)$, so that $\kappa(i)\kappa(j)\ge\kappa(i+j)$.

\begin{lemma}\label{section}
Let $H=\{x:\langle u,x\rangle=0\}$ with $u\neq0$. Then $N(P\cap H)$ is the number of nonempty faces $F$ of $P$ on which $\langle u,\cdot\rangle$ vanishes identically or takes both signs.
\end{lemma}
\begin{proof}
These are the faces with $\relint F\cap H\ne\varnothing$. For them $F\cap H$ is a face of $P\cap H$ and $\relint(F\cap H)=\relint F\cap H$. The relative interiors of the faces of $P$ partition $P$. So $F$ is determined by $F\cap H$, and a face $K$ of $P\cap H$ is $F\cap H$ for the face $F$ whose relative interior contains a given point of $\relint K$.
\end{proof}

We call the faces in Lemma \ref{section} \emph{crossing}. The polytope $P$ itself is always crossing. Whether a face is crossing depends only on the signs of $\langle u,\cdot\rangle$ at its vertices. The projection $P/\R c$ is polar to the section of $P^\circ$ by $\{n:\langle n,c\rangle=0\}$, so $N(P/\R c)=N(P^\circ\cap\{n:\langle n,c\rangle=0\})$. We apply the lemma to $P^\circ$ and note that $G\mapsto-G$ exchanges signs.

\begin{lemma}\label{shadow}
Let $c\ne0$. Then $N(P)=N(P/\R c)+2U$, where $U$ is the number of proper nonempty faces $G$ of $P$ such that $\langle\cdot,c\rangle$ is nonnegative and not identically zero on $G\du$.\qed
\end{lemma}

\section{Sections with more than a third of the faces}\label{sdescent}
By polarity it suffices to prove part (a) of Theorem \ref{descent}. We find an example in dimension five and then go up one dimension at a time. For the induction we need slightly more than the inequality. Let $r\ge2$ and $n=d+r$. We say that $x_1,\dots,x_n\in\R^d$ is \emph{suitable} if the following hold for $P=\conv\{\pm x_1,\dots,\pm x_n\}$.
\begin{enumerate}[label=(\roman*),topsep=3pt,itemsep=1pt]
\item Any $d$ of the vectors $x_1,\dots,x_n$ are linearly independent.
\item $P$ is simplicial and has the $2n$ vertices $\pm x_i$.
\item Among any $r$ indices there are two, $i\ne j$, such that $[\varepsilon x_i,\delta x_j]$ is an edge of $P$ for all four choices of the signs $\varepsilon,\delta$.
\item $N(P\cap H)>\frac13N(P)$ for every hyperplane $H$ through $0$.
\end{enumerate}

\begin{proposition}\label{base}
The rows of the following matrix are suitable, with $d=5$ and $r=4$.
\[\setlength{\arraycolsep}{4pt}
\begin{pmatrix}
0&0&-2&1&-1\\ -1&1&-1&-1&-1\\ -2&-2&0&1&1\\ -2&1&2&-1&-2\\ 2&1&-2&2&-1\\ 1&0&1&-2&-2\\ 2&-2&-1&-1&0\\ -1&-2&0&-2&1\\ 0&-1&1&1&-1
\end{pmatrix}\]
The polytope $P$ has $N(P)=1011$ faces, and its central sections have at least $341$ faces.
\end{proposition}
\begin{proof}
This is a finite calculation in integers, done by the program \texttt{descent.py}. We state its intermediate results. The proper faces of $P$ have the numbers $(f_0,\dots,f_4)=(18,124,336,380,152)$, all facets are simplices, and (i) holds. There are $144$ pairs of vertices that are not antipodal, and $124$ of them are edges. The pairs $\{i,j\}$ for which one of the four segments $[\pm x_i,\pm x_j]$ is not an edge are
\[ 12,\ 13,\ 15,\ 29,\ 39,\ 46,\ 47,\ 58,\ 67,\ 78 . \]
No four indices have all six of their pairs in this list, since $4,6,7$ is the only triangle in it. This is (iii).

By Lemma \ref{section}, $N(P\cap H)$ depends only on the signs of $\langle u,x_i\rangle$ for $i=1,\dots,9$. The sign patterns of all $u\ne0$ are obtained by composing those of the $\binom94=126$ hyperplanes spanned by four of the $x_i$. Up to reversal there are $2161$, which is the number for nine vectors in general position in $\R^5$. The least number of crossing faces over all of them is $341$, for the hyperplane spanned by $x_4,x_6,x_7,x_8$. Since $3\cdot341=1023>1011$, this proves (iv).
\end{proof}

\begin{proposition}\label{step}
If there is a suitable set of $n$ vectors in $\R^d$, then there is one of $n+1$ vectors in $\R^{d+1}$.
\end{proposition}
\begin{proof}
Let $x_1,\dots,x_n$ be suitable, $n=d+r$, and let $P$ be their polytope. Put $e=(0,1)$ and $x_i'=(x_i,\varepsilon h_i)$ in $\R^{d}\times\R$ with real $h_i$ and $\varepsilon>0$. We show that $x_1',\dots,x_n',e$ is suitable, with the same $r$, if $h$ is generic and $\varepsilon$ is small. Let $P'$ be the new polytope.

For $\varepsilon=0$ it is the free sum of $P$ and the segment $[-e,e]$. This is a simplicial polytope with vertices $\pm x_i',\pm e$, whose proper faces are the simplices $G$, $\conv(G\cup\{e\})$ and $\conv(G\cup\{-e\})$, where $G$ is a proper face of $P$ or empty. A simplicial polytope keeps its face lattice when its vertices are moved a little. So for small $\varepsilon$ the faces of $P'$ are described in the same way, with $x_i'$ for $x_i$. This gives (ii). There are $N(P)$ choices of $G$, counting the empty one, and three faces for each. We leave out the empty face and count $P'$ itself, so $N(P')=3N(P)$.

Any $d$ of the $x_i'$ together with $e$ are linearly independent by (i). The determinant of $d+1$ of the $x_i'$ is $\varepsilon$ times a linear form in $h$ whose coefficients are, up to sign, determinants of $d$ of the $x_i$. They are not zero, so for generic $h$ all these determinants are nonzero. This gives (i).

For (iii) take $r$ of the $n+1$ indices. If the index of $e$ is among them, pair it with any other one, since $[\pm e,\pm x_j']$ are edges. Otherwise use (iii) for $P$.

It remains to prove (iv). Let $H'$ be the hyperplane orthogonal to $(w,s)\ne0$, where we may assume $s\ge0$.

\emph{Let $s=0$.} Then $w\ne0$, the points $\pm e$ lie in $H'$, and $x_i'$ lies on the same side of $H'$ as $x_i$ does of $H=w^\perp$. If $G$ is a proper nonempty face of $P$, then its three faces of $P'$ are crossing if $G$ is, and otherwise none is. The faces $\{e\}$, $\{-e\}$ and $P'$ are crossing. So $N(P'\cap H')=3(N(P\cap H)-1)+3=3N(P\cap H)>N(P)=\frac13N(P')$.

\emph{Let $s>0$.} Then $e$ is on the positive side. Consider the signs of the points $x_i'$ and let $G$ be a proper nonempty face of $P$. If both signs occur on $G$, then all three faces over $G$ are crossing. If all signs on $G$ are zero, then only $G$ is crossing. If no negative sign but some positive one occurs, then only $\conv(G\cup\{-e\})$ is crossing, and in the remaining case only $\conv(G\cup\{e\})$. The faces $\{\pm e\}$ are not crossing and $P'$ is. Hence $N(P'\cap H')=N(P)-1+2a+1=N(P)+2a$, where $a$ is the number of $G$ with both signs. By (i) for $P'$ at most $d$ of the vectors $x_i'$ lie in the $d$-dimensional space $H'$. So there are $r$ indices whose points do not. Take $i$ and $j$ from (iii) for these $r$ indices. Choose the sign $\delta$ such that $x_i'$ and $\delta x_j'$ are on different sides of $H'$. These two vertices are joined by an edge. So $a\ge1$ and $N(P'\cap H')>N(P)=\frac13N(P')$.
\end{proof}

Theorem \ref{descent} follows from the two propositions. By (ii) the polar of $P$ is simple, and by Section \ref{prelim} its projections along lines have the face numbers of the central sections of $P$.

The projection of the polytope in Proposition \ref{base} along $(1,0,1,1,1)$ has $213<337$ faces. So this polytope does not answer the question in the introduction.

\section{Two ends}\label{sends}
\begin{lemma}[{\cite[Lemma 23]{SWi}}]\label{comp}
Let $A\le T\le Y$ be faces of a polytope. There is a face $G$ with $G\wedge T=A$ and $G\vee T=Y$.
\end{lemma}
\begin{proof}
Choose $G$ maximal in $[A,Y]$ with $G\wedge T=A$, and suppose $R=G\vee T\ne Y$. Then $G\neq Y$. The interval $[G,Y]$ is the face lattice of a polytope, so $Y$ is the join of the elements that cover $G$ in it. Some such $K$ has $K\not\le R$, whence $K\wedge R=G$. Then $K\wedge T=K\wedge R\wedge T=G\wedge T=A$, which contradicts the maximality of $G$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{ends}]
Since $T$ is a proper face, $0\notin T$ and $c\neq0$. By Lemma \ref{shadow} it suffices to find $a_c(T)N(T\du)$ proper nonempty faces $G$ such that $\langle\cdot,c\rangle$ is nonnegative and not identically zero on $G\du$.

Let $A$ be a nonempty face of $T$ that meets $2c-T$, and $B$ a nonempty face of $T\du$. Let $Y$ be the proper face of $P$ with $Y\du=B$, so $T\le Y$. Lemma \ref{comp} gives $G$ with $G\wedge T=A$ and $G\vee T=Y$. These two equations recover $A$ and $B$, so different pairs give different faces $G$. They are nonempty and proper because $A\le G\le Y$.

Choose $x\in A$ with $2c-x\in T$. Let $n\in G\du$. Then $\langle n,x\rangle=1$, and $\langle n,2c-x\rangle\ge-1$ because $2c-x\in P=-P$ and $n\in P^\circ$. Adding, $\langle n,c\rangle\ge0$. On the other hand $\varnothing\ne B=Y\du\subseteq G\du$, and each $n\in B\subseteq T\du$ has $\langle n,c\rangle=1$ since $c\in T$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{all}]
A $k$-polytope has at least $2^{k+1}$ faces, the empty one included. Let $[v,w]$ be an edge of $T$ and $c$ its midpoint. Then $v=2c-w$ and $w=2c-v$ lie in $2c-T$, so $a_c(T)$ is at least the number of faces of $T$ that contain $v$ or $w$. The faces that contain $v$ form the face lattice of a $(j-1)$-polytope, so there are at least $2^j$. The faces of $T$ that contain $w$ form the face lattice of a $(j-1)$-polytope $R$, in which $[v,w]$ is a vertex. Those that do not contain $v$ correspond to the faces of $R$ without this vertex. If $j\ge2$, then some facet of $R$ does not contain the vertex, and it has at least $2^{j-1}$ faces. If $j=1$, there is one such face, the empty one. So $a_c(T)\ge2^j+2^{j-1}=3\cdot2^{j-1}$, and Theorem \ref{ends} gives the first inequality, as $P/\R c$ is a centrally symmetric $(d-1)$-polytope. For the second one apply the first to the face $T\du$ of $P^\circ$, which has dimension $d-1-j\ge1$.
\end{proof}

\begin{proof}[Proof of Corollary \ref{six}]
For every polytope $Q$ the number $N(Q)$ is odd, by Euler's formula. In dimension six the numbers $f_0+f_2+f_4$ and $f_1+f_3+f_5$ of proper faces are equal, and they are even since $P=-P$. So $N(P)\equiv1\pmod4$ and $N(P)\le725$. By Corollary \ref{all} an edge $T$ satisfies $6N(T\du)\le725-243=482$, a $2$-face $12N(T\du)\le482$, and a $3$-face $24N(T\du)\le482$. For a vertex $v$ Theorem \ref{ends} gives $2N(v\du)\le482$. As $N(T\du)$ is odd, it is at most $79$, $39$, $19$ and $241$ in the four cases. This is the last sentence of the corollary, and for $P^\circ$ it is the first one. A $k$-gon has $2k+1$ faces, and $2k+1\le19$ means $k\le9$.
\end{proof}

For symmetric faces the theorem gives a bound of $3^d$ directly. The next statement is essentially in \cite{GA}, where it is formulated for perpendicular mirrors and $\kappa(d-m)=3^{d-m}$. We include the proof, since \cite{GA} is not a formal publication. A \emph{reflection} is a linear involution that fixes a hyperplane pointwise.

\begin{corollary}\label{third}
\begin{enumerate}[label=(\alph*),topsep=2pt,itemsep=1pt]
\item If $P$ has a proper nonempty face $T$ such that $T$ and $T\du$ are both symmetric, then $N(P)\ge3\kappa(d-1)$. This applies if $P$ has a symmetric facet or a symmetric $(d-2)$-face.
\item If $P$ is invariant under $m$ distinct commuting reflections, then $N(P)\ge3^m\kappa(d-m)$.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) Let $j=\dim T$. Then $N(T)N(T\du)\ge\kappa(j)\kappa(d-1-j)\ge\kappa(d-1)$, and $N(P/\R c)\ge\kappa(d-1)$. For a facet or a $(d-2)$-face $T\du$ is a point or a segment.

(b) Write the reflections as $s_i(x)=x-2f_i(x)e_i$ with $f_i(e_i)=1$. If $e_i$ and $e_k$ are parallel, then $s_is_k=s_ks_i$ forces $f_i$ and $f_k$ to be parallel, and $s_i=s_k$. So the lines $\R e_i$ are distinct. The line $\R e_i$ is the $(-1)$-eigenspace of $s_i$, hence it is preserved by $s_k$, which acts on it as $+1$ for $k\ne i$. It follows that $\R^d=W\oplus\R e_1\oplus\dots\oplus\R e_m$, where $W$ is the common fixed space, and that every subspace invariant under all $s_i$ is the sum of its intersections with $W$ and with the lines $\R e_i$.

We use induction on $m$, in all dimensions at once. For $m=0$ there is nothing to prove. Let $m\ge1$ and let $T$ be the face of $P$ where $f_1$ is largest, with maximum $t>0$. The map $\rho=-s_1$ preserves $P$ and $f_1$, fixes $e_1$ and is $-1$ on $\ker f_1$. So $T=\rho(T)$ is symmetric about $c=te_1$. The dual map $\rho^*$ preserves $T\du$, fixes $f_1$ and is $-1$ on the functionals that vanish at $e_1$. All $n\in T\du$ have $\langle n,te_1\rangle=1$. So $\rho^*$ acts on $T\du$ as the point reflection in $f_1/t$, and $T\du$ is symmetric. By Theorem \ref{ends}
\[ N(P)\ge N(P/\R e_1)+2N(T)N(T\du). \]
The reflections $s_2,\dots,s_m$ induce $m-1$ distinct commuting reflections of $P/\R e_1$, so the first term is at least $3^{m-1}\kappa(d-m)$. They preserve $f_1$, because $f_1(e_i)=0$ for $i\ge2$, and hence $T$ and $T\du$. Let $S\subseteq\ker f_1$ be the direction space of $T$, let $j=\dim S$ and $I=\{i\ge2:e_i\in S\}$. The $s_i$ with $i\in I$ act on $T-c$ as $|I|$ distinct commuting reflections of $S$. So $N(T)\ge3^{|I|}\kappa(j-|I|)$. The direction space of $T\du$ is the annihilator of $S\oplus\R e_1$, which is the dual space of $\ker f_1/S$. The other $m-1-|I|$ reflections act on it as distinct commuting reflections. So $N(T\du)\ge3^{m-1-|I|}\kappa(d-m-j+|I|)$. The product of the two bounds is at least $3^{m-1}\kappa(d-m)$.
\end{proof}

With $\kappa(5)=243$ this proves Kalai's bound in dimension six for polytopes with a symmetric facet, a symmetric $4$-face or a reflection symmetry, and in dimension $d$ for polytopes with $d-5$ commuting reflections.

\section{Corners of the six-cube}\label{scube}
\noindent\textbf{The two formulations of Theorem \ref{cube}.} Let $P=\conv V$ with $V\subseteq\{-1,1\}^6$ antipodal and spanning. The points of $V$ are the vertices of $P$. The face $P\cap\{x_i=1\}$ contains one point of each antipodal pair, hence it spans $\R^6$ and is a full facet. So the six coordinates are normals of full facets. Conversely, let $n_1,\dots,n_6$ be linearly independent normals of full facets, scaled so that the facets lie at height $1$. Then $x\mapsto(\langle n_1,x\rangle,\dots,\langle n_6,x\rangle)$ is a linear isomorphism that maps the vertices into $\{-1,1\}^6$.

\medskip\noindent\textbf{Orbits.} The $32$ antipodal pairs of corners are permuted by the signed permutations of the coordinates, a group that acts through a quotient of order $23040$. The program \texttt{cube.cpp} finds one representative of every orbit on the sets of $k$ pairs, for each $k$. For $k\le16$ it adds a pair to the representatives with $k-1$ pairs in all ways and reduces each result to a canonical form. For $k>16$ it takes complements. It also computes the stabilizers, and checks that the orbit sizes add up to $\binom{32}k$, so that nothing is missing. There are $221{,}709$ orbits of nonempty sets, and $221{,}233$ of them consist of sets that span $\R^6$.

\medskip\noindent\textbf{Faces.} A facet of $P$ lies in a hyperplane $\{a\cdot x=1\}$ that contains six linearly independent corners. The program solves the linear system for every choice of six independent signed corners and finds $124{,}590$ pairs of opposite hyperplanes. Such a hyperplane supports a facet of $P$ if and only if all points of $V$ satisfy $|a\cdot x|\le1$ and those with equality span $\R^6$. The proper nonempty faces are the nonempty intersections of facets. The program lists all of them for each of the $221{,}233$ representatives, computes their dimensions as ranks, and checks Euler's formula. Table \ref{small} shows the smallest values. The largest is $2409$.

\begin{table}[ht]\centering\small
\begin{tabular}{rrl}\toprule
$N(P)$ & orbits & $(f_0,\dots,f_5)$\\\midrule
$729$ & $377$ & $18$ different vectors, one for each Hanner polytope\\
$745$ & $10$ & $(24,116,232,232,116,24)$\\
$777$ & $102$ & $(18,96,226,260,144,32)$ and its reverse\\
$793$ & $48$ & $(20,106,238,262,138,28)$ and its reverse\\
$801$ & $119$ & $(16,88,222,276,162,36)$, $(20,108,246,264,134,28)$ and their reverses\\\bottomrule
\end{tabular}
\caption{The smallest numbers of faces of six-dimensional antipodal hulls of corners of the $6$-cube.}\label{small}
\end{table}

\noindent\textbf{Equality.} All facets of a Hanner polytope are full, by induction over products and free sums. The same holds for the Hansen polytope of a perfect graph \cite{Hansen}. Let $K$ be such a polytope in dimension six. By the first paragraph of this section the sets $V$ for which $\conv V$ is linearly equivalent to $K$ are exactly the images of the vertices of $K$ under six linearly independent facet normals. The program constructs all Hanner polytopes of dimension six, forms all these images and reduces them to canonical forms. The $18$ polytopes give $377$ different orbits, and these are precisely the orbits with $729$ faces. For the bull, whose facet normals are $(x_0,x)\mapsto x_0-2\sum_{i\in C}x_i$ for the cliques $C$, there are ten orbits, precisely those with $745$ faces. This proves Theorem \ref{cube}. \qed

\medskip\noindent\textbf{Checks.} Theorem \ref{cube} was obtained with a different program, \texttt{first/enumerate.cpp}, which is included. It finds the orbits by marking images in a table of $2^{31}$ bits, takes the hyperplanes from a bound on their coefficients, computes ranks modulo $7$, and stops counting faces when the current second value is exceeded. A script in Python then recognizes the Hanner polytopes by splitting them recursively. The two programs agree on the numbers of orbits with $k$ pairs, on the numbers of those with $729$ faces, and on the next value and its multiplicity, for each $k$ from $6$ to $32$. The numbers of orbits also agree with a count by Burnside's lemma. The face counts of $600$ random sets $V$ agree with a third program, which finds the facets by the double description method in Python. Among the orbits, $1023$ have only full facets, and they fall into $45$ classes of linear equivalence, the number of centrally symmetric $2$-level $6$-polytopes in \cite[Table 1]{Bohn}. In dimensions four and five the same program finds $4$ and $13$ classes, again as in \cite{Bohn}. The values beyond $745$ in Table \ref{small} depend on \texttt{cube.cpp} alone.

In dimension five there are $126$ orbits. The least value is $243$, exactly for the eight Hanner polytopes, and the next is $259=3^5+16$, exactly for the Hansen polytope of the path with four nodes.

\section{Small ridges in dimension six}\label{sridges}

We prove Theorem~\ref{ridges}. Write $2p=f_0(P)$, with $\dim P=6$. We start with an estimate for any centrally symmetric $P$ whose ridges have at most six vertices. We then treat the case of at most nine vertex pairs and return to the general estimate for $p\ge10$.

\medskip\noindent\textbf{A sum over facets.}
We use the toric polynomials of the fan of cones over the faces of a polytope $Q$ with the origin in its interior. For faces we work in their own affine spans after translation. Our conventions are
\[
 h_Q(z)=\sum_{Y<Q}g_Y(z)(z-1)^{\dim Q-1-\dim Y},\qquad
 h_Q(z)=\sum_{i=0}^{\lfloor\dim Q/2\rfloor}g_i(Q)(z^i+\dots+z^{\dim Q-i}),
\]
where $g_Q(z)=\sum_i g_i(Q)z^i$ and $g_\varnothing=1$. We use $g_i(Q)\ge0$ for arbitrary real polytopes \cite{Karu}. We have $g_0=1$, $g_1(Q)=f_0(Q)-\dim Q-1$ for $\dim Q\ge2$, and for $\dim Q=l\ge4$,
\[
 g_2(Q)=f_1(Q)+D(Q)-l f_0(Q)+\binom{l+1}2,
 \qquad D(Q)=\sum_{J\text{ a polygon of }Q}(f_0(J)-3).
\]
These formulas follow by comparing the three highest coefficients in the two expressions for $h_Q$.

By A'Campo-Neuen \cite[Theorem~4.2]{AC}, $h_P(z)-(1+z)^6$ is a nonnegative linear combination of the strings $z^i+\dots+z^{6-i}$ for $i=1,2,3$. The first coefficient is $2p-12$. Each string at $2$ is at least eight times its value at $1$, with $22$ to spare for $i=1$. Thus
\[
 h_P(2)\ge729+44(p-6)+8(h_P(1)-64).
\]

For a facet $F$ of $P$ put $n=f_0(F)$, $m=f_4(F)$, $e=f_1(F)$, $r=f_3(F)$, $D=D(F)$, $a=n-6$ and $b=e+D-5n+15$. Write
\[
 A=\sum_{\substack{Y<F\\\dim Y=3}}(f_0(Y)-4),\quad
 L=2a+4b+\sum_{R\text{ a facet of }F}\big(f_0(R)-5+2g_2(R)\big)
             +\tfrac23 A+\tfrac12 D.
\]
The difference $h_P(2)-N(P)$ is the sum of $g_Y(2)-1$ over proper nonempty faces. So $\sum_F L$ is an upper bound for this difference. Indeed a ridge belongs to two facets, a $3$-face to at least three and a polygon to at least four. All sums over facets in this section include both members of each opposite pair.

As we check below, each ridge has at most one polygon other than a triangle, and that polygon is a quadrilateral. Thus $D$ counts quadrilaterals of $F$. Let $t$ count its facets containing one and put
\[
 U=48(1+a+b)-6L+t-3D,\qquad W=\tfrac18\,\#\{\text{complete flags of }F\}.
\]
The term $t-3D$ accounts for part of the excess in our estimate of the polygon terms. For a quadrilateral in $k$ facets we counted $k/2$ instead of $2$. Its dual $3$-polytope has $k$ vertices. Their degrees are the numbers of ridges through the quadrilateral in the respective facets. Thus its contribution to $\sum_F(t-3D)$ is at most $2(3k-6)-3k=6(k/2-2)$ by planarity. Since $h_P(1)=\sum_F(1+a+b)$, we have
\begin{equation}\label{eq:ridgecharge}
 N(P)\ge729+44(p-6)-512+\tfrac16\sum_F U,\qquad
 \sum_F W\ge 2^6\,6!/8=5760.
\end{equation}
The second inequality is the sharp flag bound \cite{Flags}, since each complete flag of $P$ specifies a facet and a complete flag of it.

\medskip\noindent\textbf{The five types of ridges.}
A four-polytope with six vertices has a unique affine dependence up to scale. Both sign classes have at least two elements by extremality. Its facets omit either one vertex with zero coefficient or one vertex from each sign class. Indeed the values on the vertices of a nonnegative affine function are precisely the nonnegative vectors orthogonal to the dependence, and we need their minimal nonempty supports. This gives the following table for a ridge $R$. The first column counts ridges of this type in $F$. We give the sizes of the sign classes, the number $h$ of facets of $R$, the sum $\lambda$ of their edge counts and the sum $T$ of their vertex counts less four per facet.
\[
\begin{array}{crrrrrrr}\toprule
 &\text{type}& f_0(R)& f_1(R)& h& \lambda& T&g_2(R)\\\midrule
 s&\text{simplex}&5&10&5&30&0&0\\
 t&(2,2)&6&13&6&40&2&0\\
 u&(2,3)&6&14&7&45&1&0\\
 v&(2,4)&6&14&8&48&0&0\\
 w&(3,3)&6&15&9&54&0&1\\\bottomrule
\end{array}
\]
In fact the only nontetrahedral facets are two square pyramids in type $t$ and a triangular bipyramid in type $u$, obtained by omitting a zero coefficient. A ridge of type $t$ is obtained by taking a pyramid over the quadrilateral and then a pyramid again.

We call two ridges in $F$ adjacent if they meet in a $3$-face. Each such face belongs to two ridges in $F$, so each ridge has exactly $h$ neighbors and $h\le m-1$. Each triangular bipyramid is shared by two ridges of type $u$, so $u$ is even. A quadrilateral $J$ lies in at least three ridges in $F$, arranged cyclically since its dual in $F$ is a polygon. Consecutive ridges meet in square pyramids with distinct apices. Each ridge through $J$ consists of $J$ and a consecutive pair of these apices. In particular $t\ge3D$, and if $D=1$ then $t\le n-4$.

Writing $I$ for the number of vertex-facet incidences of $F$, the table gives
\[
\begin{aligned}
 m&=s+t+u+v+w,& 2r&=5m+t+2u+3v+4w,\\
 I&=5m+t+u+v+w,& 2A&=2t+u,\\
 2W&=30m+10t+15u+18v+24w.
\end{aligned}
\]
For the last formula each edge of a $3$-face extends to four complete flags in it. Let $f_{ij}$ count incidences between faces of dimensions $i,j$ in $F$. Euler's formula for vertex figures gives $f_{03}=I+3f_2+D-2e$. Since $f_{03}=A+4r$ and $f_2=e+r+2-n-m$, we obtain
\[
  e=3n-6-D+\tfrac12(m+t+u+v+2w).
\]
For the intrinsic polar $F^*$ put $D'=D(F^*)$. The dual vertex-figure identity gives $f_{14}=I+3f_2+D'-2r$. Also $f_{14}=10m+3t+4u+4v+5w$ by the table. Substitution gives
\begin{equation}\label{eq:ridgeidentities}
\begin{aligned}
 D'&=3D+4m-6n+u/2-w+12\ge0,\\
 2g_2(F^*)&=6D+3m-12n+t+3u+3v+2w+54\ge0,\\
 U&=48-12n+12m-6D+3t+4u+6v+6w.
\end{aligned}
\end{equation}

\medskip\noindent\textbf{At most nine vertex pairs.}
Suppose first that $p\le9$. If $N(P)<729$ then $P$ is a counterexample of least dimension by \cite{DL,SWZ}. By the interval case of the fiber product theorem \cite{Fiber}, one vector from each pair gives a $3$-connected vector matroid. Thus no partition of these vectors into nonempty parts has rank sum six, and if both parts have size at least two their ranks sum to at least eight. For clarity, disjoint spans give a free sum. If the spans intersect in a line, restriction to that line expresses the polar as a fiber product of the two intrinsic polars. Cut both ranges to the shorter interval. For span dimensions $a,b$ the interval inequality gives at least $3^a3^b/3=729$ faces, using only slabs and central sections of dimension at most five. In particular $p\ge8$ by partitioning off two vectors.

Under this rank condition a ridge contains at most $p-3$ vertices. Indeed they span a linear hyperplane, so a single remaining pair would give a direct summand and two would give rank sum at most seven. Hence the preceding formulas apply. We will prove $N(P)\ge817$ for $p=8$ and $N(P)\ge749$ for $p=9$ under the rank condition alone.

For $p=8$ all ridges are simplices, so $W=15m$ and $b\ge0$ gives $m\ge4n-18$. Thus $U-8W/15=48-12n+4m\ge4n-24\ge0$, and \eqref{eq:ridgecharge} gives $817$.

For $p=9$ each facet contains at most one quadrilateral. In fact the four labels of a quadrilateral give a minimally dependent set. Two such distinct sets sharing a label have union of size at most seven with two independent dependencies, so the partition by their union has rank sum at most seven. For disjoint sets, partition by one versus the remainder to get the same contradiction. Each facet uses at most one vertex from each opposite pair, so two quadrilaterals in it would have distinct label sets.

We claim that for every facet
\begin{equation}\label{eq:nineprice}
 48U-20W=2304-576n+276m-288D+44t+42u+108v+48w\ge0.
\end{equation}
For $m\ge11$ this follows from $n\le9$, $D\le1$ and $t\ge3D$. For $n=6$ the facet is a simplex, and for $n=7$ use $m\ge7$ and $t\ge3D$. If $n\ge8$ and $m\le7$ then $u=v=w=0$ by $h\le m-1$, giving $D'<0$. For $n=8$ and $m\ge9$ the right side is positive. For $n=9,m=8$ we get $D'<0$ even with $u=8$. This leaves three cases.
\begin{enumerate}[label=(\roman*),topsep=3pt,itemsep=2pt]
\item $n=m=8$. Here $v=w=0$. If $D=0$ then $2g_2(F^*)\ge0$ forces $3u\ge18$, which suffices. If $D=1$ the parity of $2r$ forces $t=4$, and $2g_2(F^*)\ge0$ gives $u\ge4$, hence $u=4$.
\item $n=m=9$. Here $w=0$ and $D'\ge0$ gives $u\ge12-6D$. So $D=1,t=3,u=6$.
\item $n=9,m=10$. If $D=0$ then $b\ge0$ gives $u+v+2w\ge8$, enough for \eqref{eq:nineprice}. If $D=1$ we need $44t+42u+108v+48w\ge408$. By \eqref{eq:ridgeidentities}, $t+3u+3v+2w\ge18$, so the left side is at least $252+30t+66v+20w$. For $t=3,5$ the parity of $2r$ forces $v$ odd, which suffices. For $t=4$ an even $v\ge2$ also suffices. With $v=0$ we need $42u+48w\ge232$ and know $3u+2w\ge14$. Since $u$ is even and at most six, only $u=4,w=1$ fails.
\end{enumerate}

We rule out the three remaining possibilities by incidence counts. Call the ridges through the quadrilateral $J$ marked. Each has four unmarked neighbors, meeting it in tetrahedra consisting of an edge of $J$ and the two apices. An unmarked ridge meets $J$ in at most an edge. To be adjacent to two marked ridges it must contain the same edge of $J$ and both corresponding pairs of apices.
\begin{enumerate}[label=(\roman*),topsep=3pt,itemsep=2pt]
\item $t=u=4$. Each unmarked ridge meets all seven others, so it consists of all four apices and an edge of $J$. All four edges occur. Thus each unmarked ridge shares five vertices with each of the two using adjacent edges. These intersections are triangular bipyramids, but it has only one.
\item $t=3,u=6$. Each unmarked ridge has seven neighbors, at least two marked. It must therefore contain all three apices and an edge of $J$, so it is adjacent to all three marked ridges. This would give $18$ adjacencies instead of $12$.
\item $t=u=4,w=s=1$. The ridge of type $w$ is adjacent to all the others, hence contains all four apices and an edge of $J$. Each ridge of type $u$ has at least two marked neighbors. It contains an edge of $J$ and either three apices, giving two marked neighbors, or all four, giving four. In the latter case its edge of $J$ must be opposite that of the ridge of type $w$, since this last ridge has only tetrahedral facets. Thus at most one ridge of type $u$ uses all four apices. The simplex has at most two marked neighbors since it has only five vertices. To reach the required $16$ adjacencies one ridge of type $u$ must use all four apices. But it cannot share a triangular bipyramid with any other ridge of type $u$. Each of the others contains three apices and uses an edge meeting that of the ridge of type $w$ in exactly one vertex, to give their common tetrahedron. Thus it shares at most four vertices with the ridge in question.
\end{enumerate}
This proves \eqref{eq:nineprice}, and \eqref{eq:ridgecharge} gives $729+132-512+400=749$.

\medskip\noindent\textbf{Any number of vertex pairs.}
Let $p\ge10$ and suppose each ridge has at most six vertices. We no longer assume $D\le1$. Rewrite \eqref{eq:ridgeidentities} as
\[
\begin{aligned}
 2g_2(F^*)&=6m-12n+54-3s-w-2(t-3D),\\
 40U-14W&=1920-480n+240m+30s+80(t-3D)+85u+144v+102w.
\end{aligned}
\]
Thus $m\ge2n-9$. For $m\ge2n-8$ the second expression is nonnegative. Otherwise $m=2n-9$ is odd, $s=w=0$ and $t=3D$. We always have $U\ge7W/20-6$. For $n\ge11$ in this last case, $m\ge13$ and $W\ge20m$, so $U\ge13W/40$.

For $n\le10$ we show that $U\ge7W/20$. Otherwise $85u+144v<240$ with $u$ even and $6\le m\le11$. The case $v=1,u=0$ would give $m=7$, impossible since $h=8$ for type $v$. This leaves $m=t=9$ or $m=11,t=9,u=2$.

In both cases the nine ridges of type $t$ fall into three groups, one for each quadrilateral. Each group uses the three pairs of its three apices. A ridge in the group has four neighbors outside it. Any ridge outside the group has zero, one or three neighbors in it, since two would require all three apices and an edge of the quadrilateral, giving all three.

For $m=9$ each ridge splits its four outside neighbors as $3+1$ between the other groups. Thus the number of adjacencies between any two groups is odd. But each group has total outside degree $12$, forcing six adjacencies between any two.

For $m=11$ the two ridges of type $u$ share a triangular bipyramid. Each has six other neighbors, split as $3+3+0$ among the groups. If both meet the same two groups, the remaining degrees of the groups are $6,6,12$. The third group must supply six adjacencies to each of the others, again impossible by parity. Otherwise the remaining degrees are $9,9,6$. Every ridge in either group of degree nine has one neighbor of type $u$, so splits its three remaining outside neighbors as $3+0$. Thus between the two groups of degree nine there are either no adjacencies or all nine, since one adjacency forces both ends to meet the entire opposite group. The degrees require exactly six, a contradiction.

For $p=10$ we have $n\le10$ for every facet, so \eqref{eq:ridgecharge} gives $N(P)\ge729$. For $p\ge11$ we use $U\ge13W/40$ throughout, obtaining $N(P)\ge729+44(p-6)-200\ge749$. Polarity gives the other cases of Theorem~\ref{ridges}.\qed

\section{Three nonzero pairs}\label{sec:three}

\begin{lemma}\label{lem:three}
Suppose that $P=-P$ has dimension six and $N(P)<729$. If a linear form is nonzero on exactly three antipodal pairs of vertices, the largest of its three absolute values occurs on just one pair.
\end{lemma}

\begin{proof}
We use $N\ge 3^d$ for $d\le5$ \cite{SWZ,DL}. By the rank argument in the proof of Theorem~\ref{ridges}, using the interval theorem of \cite{Fiber}, a partition of the vertex pairs into two classes of at least two pairs each has rank sum at least eight. Indeed $P$ would be a counterexample of least dimension. There are at least six pairs in all. The pairs on which the form vanishes span a space of dimension at most five, so they have rank five and the three remaining pairs have rank three.

Take the convex hull of each class of pairs separately and form its polar in its own span. The first polar is a five-polytope $K$. On the other span use evaluations at the three vertices with positive values as coordinates. The second polar is then the cube $D=[-1,1]^3$. Write $a,b$ for restriction of the two functionals to the common two-dimensional subspace. Identifying its dual with the plane, we have
\[
 P^\circ\cong Q=\{(x,y)\in K\times D:a(x)=b(y)\}.
\]
In fact agreement on the intersection is necessary and sufficient for a unique linear extension, and the two hulls together supply all vertex inequalities. Both maps have rank two. Their images on the two polytopes may differ. If the largest absolute value occurs at least twice, we may order the coordinates so that the kernel of $b$ has direction $(1,1,t)$, with $0<t\le1$. We show $N(Q)\ge729$.

For a polytope $X$ in the plane write $K[X]=K\cap a^{-1}(X)$. If $X$ is centrally symmetric about zero then $K[X]$ has dimension $3+\dim X$, since zero is interior to $K$. In particular
\begin{equation}\label{eq:threetest}
 N(K[X])\ge3^{3+\dim X}.
\end{equation}
We call the image of the relative interior of a nonempty face its \emph{record}, retaining multiplicities. A record is the relative interior of the image. We count $N(Q)$ by the pairs of records of $K$ and $D$ that meet. Indeed a section of a polytope by an affine subspace has one nonempty face for each face whose relative interior meets that subspace, by the tight inequalities at any point in the intersection. Apply this to $K\times D$. Likewise $N(K[X])$ counts the pairs of a $K$-record and a relative interior of a nonempty face of $X$ that meet.

A \emph{cover} of a face contains it as a facet. We use the following lifting observation. Suppose $[p,q]\subset a(K)$ is a nondegenerate segment. For each $K$-record containing $p$ there is a distinct $K$-record containing a short initial open subsegment from $p$ towards $q$. To see this, the starting records count nonempty faces of the fiber over $p$. This fiber is a face of $K[[p,q]]$. Each starting face has a cover in $K[[p,q]]$ leaving the fiber, since the extreme rays of its tangent cone modulo its directions correspond to covers and some ray increases the coordinate along the segment. The cover recovers the starting face by intersection with the fiber. Different covers have different carriers in $K$, where the carrier is the smallest containing face. Indeed their relative interiors project into the open segment, so the section rule applied on the whole line distinguishes their carriers. These carriers give the stated records. If the segment lies on a supporting line of $a(K)$ their images lie on that line.

\medskip\noindent\textbf{Two equal largest values.}
Suppose $t<1$. For a point of $D$ use coordinates
\[
 u=(y_1-y_2)/2,\qquad z=(y_1+y_2)/2,\qquad v=y_3-tz .
\]
We may take $(u,v)$ as the coordinates of its image. The inequalities are
\[
 |z|+|u|\le1,\qquad |v+tz|\le1 .
\]
Put $\alpha=1-t$, $\beta=1+t$. The two edges $E_\pm$ at $z=\pm1$ project onto the intervals $I_+=[-\beta,\alpha]$ and $I_-=[-\alpha,\beta]$ on the $v$-axis. Then
\begin{align*}
 N(K[I_+])+N(K[I_-])
 &=N(K[I_+\cap I_-])+N(K[I_+\cup I_-])\\
 &\ge 2\cdot81.
\end{align*}
Indeed a convex record meeting both open intervals meets their intersection, and the endpoints with multiplicity are unchanged. The two new intervals are centered and nondegenerate, so \eqref{eq:threetest} applies.

We claim
\[
 N(Q)\ge N(K[[-1,1]^2])+3N(K[I_+])+3N(K[I_-]).
\]
Reserve nine cube faces for the square. The whole cube and the facets $y_3=\pm1$ cover its interior and its horizontal open edges in their records by taking $z=0$. The two edges at $u=\pm1$ and their endpoints give the vertical open edges and four corners. For each $E=E_\pm$ the other nine faces assigned to it are $E$ itself, its two incident facets, its endpoints, and the four edges leaving these endpoints in those facets. The three lists are disjoint by the fixed cube coordinates.

Each record meeting the open projection of $E$ gives one pair with $E$. A record crossing the axis there also meets both incident facet records, one on each side, by the inequalities above. If instead the record is on the axis, take a cover of its face in $K$ leaving the axis on each side, using the tangent cone as before. Their records meet the respective incident facet records arbitrarily near the initial point. Each cover recovers its starting face by intersection with $u=0$ and its record misses the axis, so these pairs are new.

For a record containing a projected endpoint $p$ use the terminal cube vertex. On each side we need one more pair per such record. If $a(K)$ contains an initial segment of the projected outgoing edge, lift along it and use that edge. Otherwise $p$ lies on the boundary of $a(K)$. On that side the boundary segment of $a(K)$ from $p$ enters the open projection of the corresponding incident facet. Indeed at the same small signed $u$ it lies strictly below the outgoing edge for $v(p)>0$ and strictly above it for $v(p)<0$. This follows by convexity since zero is interior to $a(K)$ and the outgoing segment is unavailable. On the incident facet $z=\pm(1-|u|)$ with the sign of $E$, so this is precisely the side entering the open projection for small $|u|$. Lift along that boundary segment and use the incident facet. The resulting carriers project into a supporting line of $a(K)$ which meets the axis only at $p$, since it misses zero. Thus they cannot duplicate payments at the other endpoint or those whose closures meet the axis in the open projection of $E$. This proves the claim, giving $N(Q)\ge243+3\cdot162=729$.

\medskip\noindent\textbf{The body diagonal.}
Let $t=1$. Identify $B=b(D)$ with a regular hexagon, for example by orthogonal projection along the diagonal. Write $C=N(K_0)$ where $K_0=K[\{0\}]$. The cube gives the following records, as one sees by projecting its vertices, edges and facets. There are the interior of $B$, the six open boundary edges, the six vertices, the six open spokes from zero to the vertices, and the interiors of the six quadrilaterals joining zero to three consecutive vertices. The two remaining records are points at zero. Let $M,L,V,R,S$ count hits by $K$-records on the first five lists in this order. Thus
\[
 N(Q)=M+L+V+R+S+2C,\qquad M+L+V\ge243 .
\]

Give finitely many diameters of $B$ nonnegative weights totaling six. Each of the three axes through opposite vertices gets weight between one and three. At each vertex distribute its diameter weight in excess of one to its incident edges. Require that each edge receives at most one in total, including the weights of all diameter endpoints in its open part. Write $T,E$ for the weighted counts of hits on the open diameters and their endpoint pairs respectively. By \eqref{eq:threetest},
\[
 T+E\ge6\cdot81=486 .
\]

We first account for $E$. A unit at each vertex uses $V$. Endpoints in open edges use the corresponding amounts of $L$. For a weight assigned from a vertex $p$ to an incident edge, use the lifting observation along that edge to pay for the hits at $p$ from the hits on the open edge. The capacity condition allows this even for both ends of an edge. If $p\in a(K)$ but there is no initial segment to lift along, take the boundary segment of $a(K)$ from $p$ in the same angular direction. It enters the interior of $B$, since near $p$ in that direction the radial boundary of $a(K)$ lies strictly inside the hexagon edge. Lift along this segment instead. The resulting records lie in a supporting line of $a(K)$ and their closures miss zero. They meet the open hexagon over an open arc of directions. Such a record pays at most twice, at most one unit in each angular direction. Indeed its supporting line enters the hexagon interior at a unique endpoint for a fixed angular direction.

Call a face of $K$ a \emph{contact} if its closed image contains zero. For a record missing zero and meeting the open hexagon, the angular image there is a point or an open arc of length at most a semicircle. A point contributes three in $M+R+S$ and costs at most three in $T$. An arc meeting $j$ spokes meets $j+2$ quadrilaterals, since inside the hexagon each open sector between successive spokes belongs to the two adjacent quadrilaterals, and each open spoke lies in just one. It contributes $3+2j$ in $M+R+S$. Its cost in $T$ is at most $2j+1$, one for each spoke and at most one more per edge along the arc, including the edges at its ends. This uses the distribution of the excess and the fact that the arc contains no opposite directions. Thus noncontacts pay their share of $T$ and the boundary charges above. Records missing the open hexagon have no such costs.

\medskip\noindent\textbf{Contacts at zero.}
Group the contacts by their intersection $A$ with $K_0$. For each nonempty face $A$ of $K_0$ there is just one carrier $F$ in $K$ whose record contains zero and whose intersection with $K_0$ is $A$. It is the smallest face of $K$ containing $A$, hence contained in every contact in that group. Give $A$ rank $\dim a(F)$ for this argument only. The ranks are zero, one and two, and a face of rank one determines a line $\ell$ through zero. Inclusions of faces give inclusions of carriers.

Compute each group's contribution to
\[
 M+R+S+2C-T-9C.
\]
The sum over the groups is a lower bound for $N(Q)-9C-T-E$ by the preceding accounting. Apart from the carriers, any unused contacts have nonnegative contribution by the point and arc bound for records missing zero. At rank two the carrier alone gives $1+6+6-7-6=0$. At rank one it gives $1+4-7-6=-8$. Indeed the two directions on the line each hit one spoke and one quadrilateral, or two quadrilaterals.

Let $d_F$ count covers of a rank-one carrier $F$ that leave $a^{-1}(\ell)$. There is at least one on each side by the tangent cone. Each meets $K_0$ exactly in $A$, since it lies strictly to one side off $F$. Its record has all the directions of an open half-plane arbitrarily close to zero, as $a(F)$ contains a relative neighborhood of zero in the line. Write $w$ for the weight on that line, zero if unassigned. Such a cover costs $6-w$ in $T$, and hits two open spokes if $\ell$ is a spoke axis, three otherwise. Hence the group contributes at least
\begin{equation}\label{eq:threeone}
 \begin{cases}
 -8+d_F(1+w) &\text{on a spoke axis},\\
 -8+d_F(3+w) &\text{otherwise}.
 \end{cases}
\end{equation}

At rank zero $F=A$ and its own contribution is $1-7-6=-12$. Let $U$ be the tangent cone of $K$ at a relative interior point of $F$, modulo the directions of $F$. It is pointed, and $a$ descends to it with image the plane. Choose a linear form $c$ strictly positive on $U\setminus\{0\}$. The inequalities
\[
             \xi(a(x))\le c(x)\qquad(x\in U)
\]
define a bounded polygon in the dual plane containing zero in its interior. Indeed it suffices to test extreme rays, whose images positively span the plane. Suppose it has $h$ edges. At a point $\xi$ of the relative interior of each edge or vertex take the face of $U$ of equality. Its image is the normal cone at that point, generated by the active projected rays. The equality face contains no nonzero kernel vector by positivity of $c$. Thus the corresponding face of $K$ meets $K_0$ exactly in $F$. Its record has precisely the directions in the relative interior of this normal cone, attained arbitrarily close to zero by moving a short distance from $F$.

These $2h$ contacts are distinct and their angular regions partition the circle, so the total cost in $T$ is twelve. Let $s$ of the $h$ rays coincide with spokes. The rays contribute $3h$ in $M+R+S$, and the open sectors contribute $3h+2(6-s)$. Including $F$, the contribution is at least
\begin{equation}\label{eq:threezero}
             6h-2s-12\ \ge\ 4(h-3)\ \ge\ 0 .
\end{equation}

With weights two on the three spoke axes, dividing each excess equally between the two edges, \eqref{eq:threeone} gives a loss of at most two per rank-one face. Let $x$ count these faces. Together with the boundary argument we have
\[
 N(Q)\ge9C+486-2x.
\]
Separately, $2C+R+S$ gives at least 14 per rank-two face and at least 18 per rank-one face, since each departing cover contributes at least six. At rank zero the chosen contacts give six hits on spokes and $4h+6-2s\ge12$ on quadrilaterals, in addition to the two at zero. Thus
\[
 N(Q)\ge243+14C+4x.
\]
Taking twice the first bound plus the second gives $3N(Q)\ge1215+32C$. This suffices when $C\ge31$.

\medskip\noindent\textbf{The smallest central section.}
By Euler's formula $C=3+2e$ where $e$ counts the edges of $K_0$, and $e$ is even. Since $C\ge27$, only $C=27$ remains. Then the numbers of vertices and facets sum to fourteen and each is at most eight by the degree bounds. Both are even, so one is six. Three independent antipodal pairs give an octahedron, hence $K_0$ is a cube or an octahedron.

We need two refinements. First, if a rank-one carrier $F$ has $d_F=2$, the corresponding face of $K_0$ lies in a rank-one facet. To prove this take a maximal rank-one face $A'$ above it, with carrier $F'$. The carrier of every strict superface of $A'$ has rank two. Inside any such carrier both departing covers of $F$ must occur, by the tangent cone in that carrier on the two sides of the line. Their join with $F'$ is thus contained in all those carriers. Its image contains a neighborhood of zero, since $a(F')$ supplies a relative neighborhood on the line and the two covers supply points on both sides. Its relative interior therefore meets $K_0$, giving a face strictly above $A'$ contained in every strict superface of $A'$. Thus $A'$ is a facet, since otherwise an interval of rank difference two above it would give two distinct covers.

Second, a rank-zero face contained in a rank-one face contributes at least four. In the polygon construction choose a nonnegative linear form $c_0$ on $U$ vanishing precisely on the cone face corresponding to that rank-one carrier. This cone face projects onto the whole line $\ell$ of the carrier. With $c_0$ in place of $c$ the polygon is a nondegenerate segment in $\ell^\perp$. The zero inequalities force this line, and all remaining ray inequalities hold strictly near zero on the line. For $c_0+\varepsilon c$, the polygons decrease to that segment as $\varepsilon\downarrow0$. Their side directions lie in a fixed finite set from the rays of $U$. Triangles with those directions cannot converge to a nondegenerate segment, since each triple fixes their shape up to scale and rigid motion. We can therefore take $h\ge4$ in \eqref{eq:threezero}.

If no facet has rank one, use weights two as before. Now $d_F\ge3$ throughout and there is no loss in \eqref{eq:threeone}.

Suppose the rank-one facets all have the same line $\ell$. If it is not a spoke axis, give its diameter weight one and each spoke axis weight $5/3$. The two edges containing the endpoints of that diameter are full. Each of their endpoints sends $2/3$ to its other edge, and the remaining two vertices split $2/3$ equally. The weights are admissible. Formula \eqref{eq:threeone} gives no loss, since $d_F\ge3$ away from $\ell$.

If $\ell$ is a spoke axis, give it weight three and the other axes $3/2$ each. Each endpoint on $\ell$ fills both its incident edges. Each remaining vertex assigns $1/2$ to the edge it shares with another remaining vertex. Only rank-one faces on another spoke axis can lose, at most $1/2$ each. Fix an opposite pair of rank-one facets. In both polytopes they cover all vertices between them. Thus any vertex of a face losing weight has rank zero, since its carrier projects into two distinct lines. Each such vertex contributes at least four by the second refinement. The losing faces can only be edges and there are at most twice as many of them as their endpoints, since the maximum degree is four.

Finally suppose two rank-one facets have different lines. Use weights two again. Losses are at most two per face and occur only below or at rank-one facets. In the intersections of the two pairs of opposite facets every face has rank zero and contributes at least four. For the cube this gives eight vertices and four edges, enough for the other fourteen proper nonempty faces.

For the octahedron all six vertices occur in these intersections. Any two facet pairs with distinct lines also give a pair of opposite edges there, since among two distinct nonopposite triangular facets and their negatives some two share an edge. Different choices of facet pairs give different edges, since each edge lies in exactly two facets. Let $k$ be the number of rank-one facet pairs. For $k=2$ at least eight faces pay four and at most four facets and ten edges can lose two. For $k=3$ or $4$ at least $k-1$ choices of pairs have different lines. Thus at least ten faces pay four and at most sixteen can lose two.

In each of these cases the contributions sum to at least zero. Thus $N(Q)\ge9C+T+E\ge729$, contradicting $N(P)=N(Q)<729$.
\end{proof}

\section{A prism in a putative counterexample}\label{s:prism}

\begin{proposition}\label{prop:prism}
Suppose that $P=-P$ has dimension six, twenty vertices and $N(P)<729$.
Then its polygons are triangles and quadrilaterals, and some $3$-face is
combinatorially a triangular prism.
\end{proposition}

We prove the proposition by counting flags and incidences in the facets.
The finite parts of the proof are integer calculations in
\texttt{ten\_prism.py}. We give the tests and the exceptional cases below.

\subsection{Labels and ranks}

Assume the hypotheses of Proposition~\ref{prop:prism}. Call a pair of
opposite vertices a \emph{label}. A proper face uses at most one vertex
of each label. Ranks and spans of sets of labels are taken on one
representative per label. As in Section~\ref{sridges}, the bounds through
dimension five \cite{DL,SWZ} and the interval case of \cite{Fiber} imply
that the ranks in any partition into two parts of size at least two
sum to at least eight. In particular any eight labels span the space.
A $j$-face for $1\le j\le4$ has at most $j+3$ vertices, since its
linear span has dimension $j+1$. The span of a seven-vertex ridge
is a hyperplane containing just its seven labels.

We shall use the following consequence of Lemma~\ref{lem:three}.
A linear form nonzero on exactly three labels attains its largest
absolute value on just one of them. Thus across any seven-vertex
ridge of a full facet the other facet has exactly eight vertices.
Indeed, subtract the two supporting forms normalized to one. Their
difference vanishes on the ridge and is nonzero on the three remaining
labels, since none of the three extra vertices of the full facet
belongs to the other facet. Each vertex of that other facet off the
ridge gives absolute difference two, so there is only one. Also two
nine-vertex facets sharing a seven-vertex ridge omit different labels.
Otherwise the difference of their forms would be supported on at most
two labels, contrary to the rank condition.

Call the four labels of a quadrilateral a \emph{block}. Any four
vertices of a polygon give a circuit, that is, a minimally dependent
set, since any three are affinely independent in a supporting plane.
If there is a pentagon, or two distinct blocks meet in three labels,
there is a five-set of rank three. Its complement is independent and
every four-element circuit lies in the five-set. Indeed, otherwise it
must meet that set, giving a union of size at most eight and nullity
at least three. This violates the rank bound. Thus in this case each
facet contains at most one polygon other than a triangle, since two
would share at least three vertices. In particular this case cannot
contain a triangular prism.

We record restrictions for the other case, where distinct blocks
meet in at most two labels. Suppose $A,B$ are blocks with
$|A\cap B|=2$. Then $H=A\cup B$ has rank four by the two circuit
relations and the rank bound. The other four labels $O$ are independent,
and any two of them are independent modulo the span of $H$. Hence
every block outside $H$ uses exactly three labels of $O$. Within $H$
the complementary pairs of distinct blocks are disjoint, so there are
at most three internal blocks.

Two external blocks must share exactly two labels of $O$. Their
union $H'$ consists of $O$ and two labels of $H$, and has rank four.
A third external block would have at most one label outside $H'$,
so would be contained in $H'$. There the two labels from $H$ are
already used in the complementary pairs, making a third block with
three labels in $O$ impossible. Each internal block of $H$ uses at
least three labels outside $H'$, so misses one of the two labels in
$H\cap H'$. This rules out three internal blocks, and forces one of
these two labels into each of $A\setminus B,B\setminus A$.

Consequently there are at most four blocks if two meet twice.
A facet on nine labels can contain four only in the case of three
internal blocks and one external. If all intersections have size at
most one, four blocks require at least $16-6=10$ labels. Equality
uses six labels shared by pairs of blocks and four private labels.
A fifth block must consist of those four private labels, leaving no
possible sixth.

For the rest of this section suppose there is no triangular prism
$3$-face. A $3$-face with two quadrilaterals uses exactly six labels
$H$ as above, since the quadrilaterals must share an edge. It cannot
have three quadrilaterals. Indeed Euler's formula would give nine
edges, so it would be simple with two triangular faces. By disjointness
of the three complementary pairs each vertex would lie in exactly
one triangle. The three remaining edges would join the two triangles
in a perfect matching, giving a prism. We call a $3$-face with two
quadrilaterals a \emph{wedge}.

For a wedge the only four-element circuits in $H$ are $A,B$. To see
this, write its two affine relations, one supported on
each quadrilateral, as the rows of a matrix on the six signed vertices.
They span all linear relations, which are affine since a supporting
form is constant one. On each private pair the two columns are
opposite in direction, as the coefficients at adjacent vertices of
a quadrilateral have opposite signs. The two columns on the common
edge have opposite signs in each row. Any new four-element circuit
would require canceling both common columns, making them proportional
and hence opposite in direction. A positive dependence of these two
columns gives an affine function zero on the other four vertices
and positive on these two, exposing a third quadrilateral.

A wedge in a facet belongs to two ridges, both pyramids over it.
There is at most one wedge on a given $H$ in a facet, since the signs
are fixed. A second wedge must use the two external blocks and thus
requires all ten labels in the facet.

\subsection{The sum over facet pairs}

We extend the calculation of Section~\ref{sridges} to seven-vertex
ridges. In this section and the next we sum over just \emph{one} facet
of each opposite pair unless otherwise indicated. Keep the notation
$n,m,e,r,I,D,D',W$ for a facet $F$. Thus we count vertices, ridges
of $P$ in $F$, edges, $3$-faces, vertex-ridge incidences, the two
polygon excesses for $F$ and its intrinsic polar, and one eighth of
the complete flags of $F$, respectively. Write $z_J$ for the number
of ridges in $F$ containing the polygon $J$ and put
\[
 X=\sum_{J}(f_0(J)-3)(z_J-3),\quad
 U=24-6m-4e+4r+2I-7D+X,\quad Z=40U-14W.
\]
Here $U$ extends the earlier definition by replacing $t-3D$ by $X$.
For clarity, writing $A_F=\sum_{\dim Y=3,\,Y<F}(f_0(Y)-4)$, the
identities needed are
\[
\begin{aligned}
 A_F&=I+e-r+6-3n-3m+D,\\
 W&=12-6n-6m+4e+4r+I+D+D',\\
 X&=6-3n-3m-e-r+2I-D-D'.
\end{aligned}
\]
The first follows by Euler on the vertex figures, as before. Counting
flags and using Euler on $3$-faces gives
$W=f_{13}=f_{03}+f_{23}-2r$, where $f_{23}=3f_2+D'$. Counting the
edge incidences of the polygons in those $3$-faces gives
$2W=9f_2+3D+3D'+X$, proving the last two formulas. Summing $g_2$
over the ridges in $F$ now gives $12-6n+4m+2e-I+2D$, using
$f_{14}=I+3f_2+D'-2r$ and $\sum_R D(R)=3D+X$. Substitution in
$48(1+a+b)-6L+X$ of Section~\ref{sridges} gives precisely $U$.

For $P$ put
\[
 T=\tfrac12(g_2(P)-9)=\tfrac12(f_1(P)+D(P)-108).
\]
It is a nonnegative integer by \cite[Theorem~4.2]{AC} and antipodal
pairing. In the derivation of \eqref{eq:ridgecharge} retain the excess
on the second string $z^2+z^3+z^4$ as well. Its value at two exceeds
eight times its value at one by four, so we gain $8T$. The planarity
argument applies to every polygon with multiplier $f_0(J)-3$.
Thus by the flag bound \cite{Flags}
\[
 N(P)\ge393+8T+\tfrac13\sum_F U,\qquad \sum_F W\ge2880.
\]
Euler's formula and antipodal pairing give $N(P)\equiv1\bmod4$.
Since $N(P)\le725$, we need
\begin{equation}\label{eq:tenbudget}
 \sum_F U\le996-24T,\qquad \sum_F Z\le-480-960T.
\end{equation}

\subsection{Local bounds}

For each ridge $R$ write $(v,h,\lambda,\alpha,d,\beta)$ for its
number of vertices, number of facets, sum of the edge counts of
its facets, sum of their vertex counts less four each, $D(R)$,
and number of its facets with six vertices, respectively. We often
specify a type by $\lambda$ when unambiguous. Call a ridge with two
quadrilaterals meeting in a single vertex \emph{mixed}. Put
\[
 B(R)=480+240(v-5)-80\alpha-7\lambda-40d.
\]
In a facet $F$, the sums of $v,h,\lambda,\alpha,d$ over its ridges
are $I,2r,2W,2A_F,3D+X$. Substitution gives
\begin{equation}\label{eq:tenlocal}
 Z=40(48-12n)+\sum_R B(R)+80X.
\end{equation}

Give a seven-vertex ridge weight $220$, reduced to $20$ if it
contains a pentagon and to zero if it is a pyramid over a wedge.
All smaller ridges have weight zero. Write $c(F)$ for the sum of
the weights in $F$.

\begin{lemma}\label{lem:tenlocal}
Under our assumption that there is no triangular prism $3$-face
the following statements hold.
\begin{enumerate}[label=(\roman*),topsep=3pt,itemsep=2pt]
\item For $n\le8$, $Z\ge c(F)$ and $Z-c(F)+14W\ge1680$.
For $n=10$, $Z\ge-c(F)$.
\item For $n=9$, negative $Z$ is possible only with two disjoint
quadrilaterals and $Z=-436$ or $-44$, with a mixed ridge and
$Z\ge-90$, or with a wedge and $Z=-44$. Except at $-436$,
$Z+14W\ge1680$.
\item For $n=9$ with just one quadrilateral and no other polygon
larger than a triangle, absence of type $57$ implies
$Z\ge110$ times the number of type $52$ ridges.
\item For $n=9$ with just one quadrilateral or two meeting once,
all other polygons triangles, absence of types $56,57$ implies
$Z\ge22$ times the number of type $55$ ridges.
\end{enumerate}
\end{lemma}

We give the verification and some further information about the
negative cases. It uses only necessary conditions.

\medskip\noindent\textbf{The small lists.}
For ridges and for facets on at most eight vertices, the space of
affine relations has dimension at most two. Use the columns of a
matrix whose rows form a basis of this space. An omitted set of
vertices is the support of a nonnegative affine function precisely
when the corresponding columns have a dependence with all coefficients
positive, by orthogonality. Minimal nonempty supports give complements
of facets. Rank zero gives the simplex, and rank one was described in
Section~\ref{sridges}. In rank two with $k$ distinct unoriented lines,
record the cyclic order of their $2k$ rays, with antipodes $k$ steps
apart. Record multiplicities, allowing zero columns separately.
Every open half-plane bounded by a listed line has at least two
columns. The all-ones affine function shows that both sides occur,
and a side with a single column contradicts the affine function
vanishing just at its vertex and positive elsewhere. The minimal
positive dependences are a singleton zero, an opposite pair or a
triple whose three cyclic gaps are each less than $k$. This exhausts
the lists. Intersect the resulting facets to get all faces, with
codimensions by longest chains.

The function \texttt{small} generates these data. For $n\le8$ we
test (i) directly. The $26$ resulting ridge tuples include the five
types of Section~\ref{sridges} and the following types used below.
\[
\begin{array}{rrrrrrl}\toprule
 v& h&\lambda&\alpha&d&\beta&\\\midrule
 7&7&50&4&2&2&\text{twice a pyramid over a pentagon}\\
 7&7&50&4&2&1&\text{pyramid over a wedge}\\
 7&7&52&4&1&0&\\
 7&8&55&3&1&0,1&\\
 7&8&56&4&2&0&\text{mixed, with seventeen edges}\\
 7&8&57&3&0&0&\\\bottomrule
\end{array}
\]
Every ridge with $d\ge2$ is displayed. In type $57$ every set of
four vertices meets some facet of the ridge in exactly three vertices,
also checked on the list. For $n\ge9$ one has $m\ge8$. Indeed if
$m\le7$ then $h<m$ allows only types $30,40$. Thus $D\le2$ by
$3D\le\sum_R d$, whereas $D'=3D+4m-6n+12<0$ by substitution.

\medskip\noindent\textbf{Multisets of ridges.}
For $n=9,10$ fix $D$ and enumerate multisets of $m$ tuples.
The target lower bound for $Z$ is zero at $n=9$ and $-c(F)$
at $n=10$, with separate tests for (iii) and (iv) using the
bounds and exclusions there. By \eqref{eq:tenlocal}, subtracting
the target leaves a constant $40(48-12n)-240D$ and for each ridge
the cost $B(R)+80d$ less its contribution to the target. All these
costs are positive. The least cost bounds $m$, and on listing
tuples in nondecreasing cost, a prefix cannot lead to a deficit
if repetition of its last cost already suffices.

In addition to $h<m$, require the sums of $h,\lambda,\alpha,\beta$
even and $X\ge0$. Recover $e$ from $A_F$, then $D'$ from $W$.
Require $D'\ge0$, nonnegative $g_2$ for $F$ and its intrinsic
polar \cite{Karu}, and
\[
 e+2D\le\tbinom n2,\qquad r+2D'\le\tbinom m2.
\]
The latter inequalities count missing diagonals, since a diagonal
cannot belong to two polygons. The small lists give
$\alpha-2d-(2-d)\beta$ triangular bipyramids per ridge without a
pentagon, and none on a ridge with a pentagon. No ridge can account
for more than half their total, since each such $3$-face in $F$
belongs to two ridges. The remaining tests in
\texttt{eligible\_profile} are as follows.
\begin{itemize}[topsep=3pt,itemsep=2pt]
\item In the absence of a pentagon, the number of pyramids over
wedges is twice the number of wedges. The latter is at most one for
$n=9$ and two for $n=10$. A pair of quadrilaterals in a mixed
ridge determines its seven vertices. Thus the number of mixed
ridges plus the number of wedges is at most $\binom D2$.
The small lists give $d\beta$ incidences between quadrilaterals
and six-vertex $3$-faces in each ridge, so $\sum_R d\beta$ is even.
\item With one quadrilateral $J$ and no pentagon, the
$z=\sum_R d$ ridges through $J$ occur in cyclic order. Consecutive
intersections have one or two vertices off $J$, disjoint between
distinct intersections. A vertex outside $J$ in two of these ridges
must lie in such an intersection. Counting the vertices off $J$
therefore gives
\[
 z+\#\{\text{seven-vertex ridges through }J\}
              -\tfrac12\sum_R d\beta\le n-4 .
\]
\item For a pentagon the corresponding bound is $\sum_R d/2\le n-5$.
At most one seven-vertex ridge in $F$ can omit the pentagon.
It could use at most two of the pentagon vertices and so must use
all five independent outside labels. They determine a hyperplane
containing at most seven labels, and $F$ fixes the signs.
\end{itemize}

The pentagon tests have no deficient multiset. For $n=10$ without a
wedge there are two remaining rows, given by $\lambda$ with
multiplicities.
\[
\begin{array}{rrl}\toprule
 D&Z&\text{types}\\\midrule
 3&-70&40^9,45^2\\
 4&-312&40^{10},56\\\bottomrule
\end{array}
\]
Both have $X=0$. Group the type $40$ ridges by their quadrilateral.
Each quadrilateral $J$ lies in three ridges, meeting in square pyramids
with distinct apices $a,b,c$. Each type $40$ ridge is twice a pyramid
over its quadrilateral and has four neighbors outside its group along
tetrahedra.

Suppose a type $40$ ridge of another group meets two group members at
$J$ along tetrahedra. They consist of the same edge of $J$ and the
two respective apex pairs. Thus the outside ridge contains all three
apices, and meets the third ridge at $J$ in at least that edge and
its two apices. Unless this third ridge also contains the quadrilateral
of the outside ridge, the intersection must again be a tetrahedron.
In the outside ridge the three tetrahedra would then have just the
edge of $J$ in common and the three pairs of $a,b,c$ as remaining
edges. But each tetrahedron consists of the two fixed pyramid apices
and an edge of a four-cycle, which has no triangle.

Thus two groups of sizes $i,j$ have at most $\min(i,j)$ tetrahedral
adjacencies, except for the pair coupled by a mixed ridge, where we
use $ij$. For group sizes $(3,3,3)$ and $(3,3,2,2)$ these bounds
sum to $9$ and $15$. The ridges outside the groups supply only $12$
and $4$ tetrahedra respectively, so at least $(36-12)/2=12$ and
$(40-4)/2=18$ adjacencies are needed, both impossible.

\medskip\noindent\textbf{Placing the ridges.}
For $n=10$ with a wedge the remaining multiset counts at $D=2,3,4$
are respectively $1,48,97$. Encode the vertices of $F$ by bits
numbered from zero. Label the two quadrilaterals of the wedge by
masks $15,51$, so $H$ has mask $63$. Number the two apices over
the wedge first among $O$, giving the two pyramids masks $127,191$.
A single external quadrilateral uses a shared or private label of $H$
and omits one member of $O$, an apex or a nonapex. For two external
quadrilaterals use one private label from each internal quadrilateral.
The two distinct omissions include zero, one or both apices, giving
three choices up to interchanging the internal blocks.

A seven-vertex ridge cannot meet $H$ in exactly five labels.
Any five of $H$ span $H$, since each label belongs to a circuit,
and two outside labels then span the quotient. With four labels
of $H$ the ridge needs a four-element circuit there, so it must
contain one of the two internal quadrilaterals. Apply the five-label
test also to $H'$ if present. Any pyramid over a wedge must be one
of the two specified or contain $H'$.

For $n=9$ the multiset counts at $D=0,1,2,3,4$ are
$0,0,45,74,0$. Two quadrilaterals meet in zero, one or two vertices.
Three meeting pairwise at most once must meet pairwise at distinct
singletons to fit on nine vertices. For a pair meeting twice, a third
is the remaining internal quadrilateral or uses three outside labels
and one shared or private label. The only possible fourth is given by
the rank argument above.

In the separate test of (iii) the only candidate has types
$30^2,40,45^4,52^2$. The three ridges through the quadrilateral meet
in square pyramids with three distinct apices. The two further
vertices of the type $52$ ridges are distinct and unused by any
other ridge through the quadrilateral. This fixes the three sets up
to relabeling. In (iv) there are no candidates at $D=1$ and $26$
at $D=2$.

In both sizes the function \texttt{placements} tries all sets of
vertices for each ridge, ordering identical types by their masks.
Require the prescribed number of quadrilaterals and never just three
vertices of one. If two ridges share four or more vertices and their
intersection is not a quadrilateral, they meet in a $3$-face.
Thus each ridge needs $h-\alpha+\beta,\alpha-2\beta,\beta$
such intersections of sizes $4,5,6$, respectively. Check these
counts during placement, and allow triple intersections of size
at least four only in a quadrilateral. Indeed just two ridges
contain a given $3$-face in $F$. At completion require each vertex
in at least five ridges. Intersect the sets as before, verify the
vertices and all polygons other than triangles, and require every
closed interval of rank two to have four elements.

There are no survivors for ten vertices or for (iii),(iv).
For nine vertices the remaining counts, including repetitions, are
\[
\begin{array}{rlr}\toprule
 Z &\text{quadrilateral masks}&\text{placements}\\\midrule
 -436&15,240&144\\
 -90&15,113&72\\
 -44&15,51&48\\
 -44&15,240&576\\
 -24&15,113,402&8\\\bottomrule
\end{array}
\]
For each row the check gives (ii). For the row with a wedge it
also finds the two seven-vertex ridges $A\cup S,B\cup S$ where
$S$ consists of the three outside labels used by $F$.

\medskip\noindent\textbf{The two disjoint quadrilaterals.}
For masks $15,240$ we also try every possible further block $C$
on the ten labels in \texttt{check\_disjoint}. It meets each of the
two given blocks at most twice. A seven-vertex ridge cannot use just
three of its labels since the fourth would also be in its span.
For each six-set formed by $C$ with a block meeting it twice, apply
the restrictions on external blocks and the five-label test above.
If a ridge contains that six-set, the latter must occur in the
intersection list. Indeed its signed vertices span an affine
three-space and the ridge has just one other vertex.

The following conclusions use only the indicated facet and the rank
restrictions, so they hold also in the next section.
\begin{itemize}[topsep=3pt,itemsep=2pt]
\item At $Z=-436$ no third block is possible. In this case and
at $Z=-44$ with disjoint quadrilaterals, $-Z$ is at most $110$
times the number of type $52$ ridges.
\item At $Z=-44$ with disjoint quadrilaterals one has $W=186$.
There are three seven-vertex ridges of types $52,55,55$.
Both type $55$ ridges contain the same quadrilateral $B$.
Write $A$ for the other. Every further block $C$ meets $B$
once and $A$ twice and uses the label omitted by $F$.
\end{itemize}
This completes the verification of Lemma~\ref{lem:tenlocal}.

\subsection{Stresses on seven-vertex ridges}

Triangulate all polygons, making opposite choices correspond under
central inversion. By Whiteley's rigidity theorem as stated in
\cite[Theorem~2.3]{SWZ}, the edges and added diagonals, called bars,
give an infinitesimally rigid framework on the vertices. On velocity
fields equal at opposite vertices, the only infinitesimal motions
are translations, since a skew linear part would vanish on all
vertex vectors. The linear map giving first-order changes in squared
bar lengths therefore has rank $60-6=54$ on this space, even if we
keep just one bar per opposite pair since the changes are opposite.
The space of \emph{odd} equilibrium stresses, with weights negated
at opposite bars, has dimension at most
$(f_1(P)+D(P))/2-54=T$. Indeed a stress restricts to a vector
annihilating the image of this map, and the restriction determines it.

Each mixed ridge gives a nonzero odd stress. On its seven signed
vertices take the two affine relations $a,b$ of the quadrilaterals,
extended by zeros. The symmetric matrix $ab^{\mathsf T}+ba^{\mathsf T}$
annihilates constants and vertex coordinates. Its off-diagonal entries
therefore give an equilibrium stress on the complete graph. The only
missing edges of the ridge are the four diagonals of the two
quadrilaterals, by the seventeen-edge count. Add multiples of
$aa^{\mathsf T}$ and $bb^{\mathsf T}$ independently to cancel the
two unchosen diagonals. The nine cross entries between the two
three-element differences remain nonzero. Subtract the antipodal
stress.

For any two distinct mixed ridge pairs these stresses can be made
independent. In both quadrilaterals of the first ridge choose the
diagonal through the common vertex. The unchosen diagonals already
have zero weight, and the support is connected on all seven vertices.
A proportional stress on another mixed ridge would use all seven
labels with the same signs up to reversal, since a connected set of
bar orbits fixes all relative signs. This would be the same ridge.
Thus for $T=0$ there is no mixed ridge, and for $T=1$ there is at
most one opposite pair, affecting just two facet pairs.

If a wedge $Y$ lies in $k$ facets of $P$, it lies in $k$ ridges.
These are pyramids with distinct signed apices outside $H$, each
joined to all six vertices of $Y$. We claim $T\ge2(k-3)$. On these
$6+k$ vertices the space of affine relations has dimension at least
$k-1$. Extend two independent relations $a,b$ on $Y$ by $k-3$
relations $c$. Use the matrices
\[
 aa^{\mathsf T},\quad bb^{\mathsf T},\quad
 ab^{\mathsf T}+ba^{\mathsf T},\quad
 ac^{\mathsf T}+ca^{\mathsf T},\quad bc^{\mathsf T}+cb^{\mathsf T}
\]
with $c$ ranging over the extension. They give $3+2(k-3)$ independent
stresses on the complete graph. Indeed the vectors extend to a basis
and the diagonal entries are determined by zero row sums. These
matrices have no entries between two apices. Within $Y$ there are
only three missing bars, since Euler gives ten edges and we added
two diagonals. Setting the three missing entries to zero leaves
dimension at least $2(k-3)$. Every supported bar touches a signed
vertex of $Y$ and no apex lies in $H$, so antipodal subtraction is
injective on this space. This proves the claim.

\subsection{Transferring the charge}

Work throughout on opposite pairs. Give each full facet the
prescribed weight of each of its seven-vertex ridges from the
eight-vertex neighbor. By Lemma~\ref{lem:tenlocal}(i) all such
facets now have nonnegative charge. No seven-vertex ridge in a
nine-vertex facet can have a full neighbor.

If there are two disjoint blocks, no seven-vertex ridge can have
type $57$. The three labels outside the ridge cannot meet either
block just once by the hyperplane condition on circuits, so the
ridge contains an entire block. Its signed vertices give four
affinely dependent points, no three collinear. No facet of the
ridge meets those four in just three, contradicting the four-set
test for type $57$.

If a nine-vertex facet has $Z=-436$, only the two disjoint blocks
exist. Give each negative nine-vertex facet $110$ across each type
$52$ ridge. If the ridge contains $A$, it contains just two labels
of $B$ and the extra label of the facet. An eight-vertex neighbor
has the required amount in its weight allowance. A nine-vertex
neighbor omits a different label, so has only three labels of $B$
and just one quadrilateral. It can pay by
Lemma~\ref{lem:tenlocal}(iii). Thus $\sum Z\ge0$, contradicting
\eqref{eq:tenbudget}.

Otherwise let $Z'$ denote the charge after the transfers to full
facets. Then $Z'\ge-90$, with losses exceeding $44$ only on
facets containing a mixed ridge. Moreover $Z'+14W\ge1680$ in
every facet. For $n\le9$ this follows from
Lemma~\ref{lem:tenlocal}, and for $n=10$ we have $m\ge8$ and
$W\ge15m$ by the ridge list. It follows from \eqref{eq:tenbudget}
that there are at most $23$ facet pairs. For $T\ge2$ this is
impossible as $23\cdot90<480+2\cdot960$. For $T=1$ the total
losses are at most $2\cdot90+21\cdot44<480+960$.

It remains to consider $T=0$. No mixed ridge occurs. For each
negative nine-vertex facet $F$ with disjoint quadrilaterals
$A,B$, transfer $22$ to it across each of its two type $55$
ridges through $B$. Eight-vertex neighbors have the required
allowance. A nine-vertex neighbor $G$ must omit a label of $A$.
Any further block $C$ uses the label $y$ omitted by $F$, one label
of $B$ and two of $A$. The set $A\cup\{y\}$ has rank four, since
rank three would force the complementary five labels containing $B$
to be independent. All such $C$ therefore use the same label of
$B$. Otherwise two rank-four sets $A\cup C$ would contain the
same rank-four five-set and their union of size seven could not
have rank four. Two distinct such $C$ cannot both occur in $G$,
since they already share two labels and would together require
all of $A$. Thus $G$ contains only $B$ or two quadrilaterals
meeting once, and Lemma~\ref{lem:tenlocal}(iv) covers the transfer.

Any remaining loss is $44$ at a facet with a wedge. Fix one such
wedge on $H=A\cup B$. The two ridges $A\cup S,B\cup S$ found in
the placement test span distinct hyperplanes. Take forms vanishing
on the respective hyperplanes, normalized to one on a representative
of the fourth outside label. Their nonzero difference vanishes
on $O$ and on $A\cap B$. Hence the two common labels are dependent
modulo the span of $O$, since this quotient has dimension two.

There cannot be two external blocks. Otherwise the set $H'$ above
would put a private label of each quadrilateral in the span of $O$.
Each circuit relation would put the other private label in the
span of the two common labels modulo the span of $O$, leaving rank
at most one in the quotient. Thus $H$ is the only possible six-set
of a wedge. The two internal blocks are the only four-element
circuits there, and an external block meets either at most once.

At most two signings of $H$ up to reversal can give wedges.
The relative signs on the common edge are fixed by requiring
opposite coefficients there in the signed relation of $A$. Fix
those signs. On either private pair the two terms must have
opposite signs and their sum is prescribed. There is at most one
choice unless the sum is zero. If it were zero on both private
pairs, the relations would be proportional on the common edge,
already excluded for a wedge. Thus at most one pair allows two
choices. Each signed wedge belongs to just three facets since
$T=0$. The remaining losses total at most $2\cdot3\cdot44=264$,
again contradicting \eqref{eq:tenbudget}. This proves
Proposition~\ref{prop:prism}.\qed

\section{Parallel joining edges}\label{s:parallel}

\begin{proposition}\label{prop:parallel}
Under the hypotheses of Proposition~\ref{prop:prism}, in every
triangular prism $3$-face of $P$ the three edges joining the two
triangular bases are parallel.
\end{proposition}

\subsection{Signs on the six labels}

Take one such prism $Y$. Its six labels $H$ split into the pairs
of ends of the three joining edges. Each union of two pairs is
an internal block. By Section~\ref{s:prism}, the only possible
additional block $C$ uses three of the four outside labels $O$
and one label $h$ of $H$.

Write the signed vertices of the pairs in $Y$ as $u_i,v_i$ for
$i=1,2,3$. There is a common nonzero vector
\[
 \ell=\alpha_i u_i-\beta_i v_i,\qquad \alpha_i,\beta_i>0,
 \qquad i=1,2,3.
\]
Indeed the relations on pairs $1,2$ and $1,3$ span all relations
on $H$. The relation on $2,3$ shows that the first two are
proportional on pair $1$. Each pair is an edge in the respective
quadrilaterals, giving opposite signs of the coefficients, so we
can order the two vertices suitably. These relations also show
that the only four-element circuits in $H$ are the internal blocks.

The three differences $\alpha_i-\beta_i$ are equal by evaluation
at a supporting form normalized to one. A zero difference gives
the desired conclusion. Suppose it is nonzero. Negate $\ell$
and exchange the orderings if necessary, then rescale to make
the common difference one. Put $\sigma_i=\alpha_i+\beta_i$.
Any normalized supporting form using all six labels has absolute
value on $\ell$ either one or simultaneously all three sums
$\sigma_i$. In the first case the signing is exactly $Y$ up
to reversal. In the second no internal quadrilateral can occur
with those signs, since saturation at a common sum forces the
omitted pair tight as well.

An internal quadrilateral on pairs $i,j$ has its prism signing and
at most one other signing up to reversal. An alternative requires
magnitude $\sigma_i=\sigma_j$ strictly below the remaining sum,
by a form exposing just the quadrilateral. Thus two internal
quadrilaterals agreeing in signs on their common pair must have
the prism signing. Any face containing both contains $Y$ up to
reversal. In particular $Y$ is the only prism pair, no wedge
occurs, and facets away from $\pm Y$ have at most two quadrilaterals,
at most one if full.

Let $k$ count the facets containing $Y$, equivalently the length
of its dual polygon. Keep the facet and ridge notation of
Section~\ref{s:prism}, and put $V=Z-\tfrac25W$. We claim that
\begin{equation}\label{eq:parallelbudget}
 \sum_F V\le-1632-960T-560(k-3).
\end{equation}
Indeed $\sum W\ge2880$ accounts for the change in the constant
in \eqref{eq:tenbudget}. For $Y$ the overestimate in the $3$-face
part of the charge was $\frac23(6-4)(k-3)$, giving $320(k-3)$
after multiplication by $6$ and $40$. For each of its quadrilaterals
let the dual $3$-polytope have $a$ vertices and $b$ edges. The
planarity correction had left $3(a-4)-(2b-3a)=2(3a-6-b)$ unused
in $U$, twice the sum of facet lengths less three each in that
dual polytope. One facet is the dual $k$-gon of $Y$. In $Z$ this
gives another $3\cdot80(k-3)$. The two gains are additive since
they come from different terms of the toric recurrence.

\subsection{Counting mixed ridges}

\begin{lemma}\label{lem:mixed}
There are at most $3T/2$ opposite pairs of mixed ridges.
\end{lemma}

\begin{proof}
A mixed ridge consists of two quadrilaterals meeting at a single
vertex. One has an internal block $A$, the other has block $C$.
There are at most two choices of $A$, since it must contain $h$.
Fix representatives of the ten labels and choose each mixed ridge
up to reversal to have positive sign at $h$. For $A$ let $I_0$ be
the pair in $A$ not containing $h$, and put $J_0=C\setminus\{h\}$.
The other possible internal block through $h$ omits $I_0$.

Project the odd stresses constructed in Section~\ref{s:prism} onto
the bar orbits between $I_0$ and $J_0$, using zero for a missing bar.
For each $i\in I_0$, $j\in J_0$ the two possible bar orbits are
indexed by the sign of the $j$-end when the $i$-end is positive.
Fix circuit coefficients $a_i,b_j$ of the two blocks on the chosen
representatives. On the signed vertices they become $s_i a_i,s_j b_j$,
where $s$ denotes the signs. In the symmetric stress matrix the
$i,j$ entry is their product, unchanged by the diagonal corrections.
After antipodal subtraction the weight on the representative with
positive $i$-end is $a_i b_j s_j$ on the orbit indexed by $s_i s_j$,
and zero on the other. Summing and differencing these two entries
after division by $a_i b_j$ extracts $s_j$ and $s_i$ by a linear
map fixed for the given $A$.

The possible sign vectors on $I_0$ are linearly independent. There
is just one for the prism assignment, and any second assignment
changes the relative signs. The vectors on $J_0$ are also linearly
independent. Indeed $C$ permits at most three signings up to reversal,
by the three partitions into two positive and two negative terms
in the affine relation. With $h$ fixed, no two $J_0$ patterns can
be opposite, since the nonzero coefficient at $h$ would have to
equal its negative. Any three cube sign vectors in dimension three,
distinct up to reversal, are independent. Make their first coordinates
positive and use three corners of a square.

Hence the extracted pairs of vectors span a space of dimension equal
to the rank of the edge incidence vectors of a bipartite graph with
parts of size at most two and three. The graph is simple since the
two sign patterns determine both quadrilaterals and hence the ridge.
For a connected component with $a,b$ vertices in the parts and at
least one edge, the rank is $a+b-1$ by a spanning tree. The number
of edges is at most $ab\le3(a+b-1)/2$. We may add the ranks over
components and then over the two choices of $A$, since the projection
using the private pair for each choice is zero on the stresses of
the other. The odd stress space has dimension at most $T$, proving
the lemma.
\end{proof}

\subsection{A stronger local estimate}

Transfer $180$ to a full facet from its eight-vertex neighbor
across each seven-vertex ridge except the pyramids over $\pm Y$.
Transfer $60$ to a nine-vertex facet with disjoint quadrilaterals
and $Z=-44$ across each of its two type $55$ ridges. Denote the
resulting charge by $V'$. We shall prove
\begin{align}
 V'&\ge -320\,\mathbf{1}_{\{\text{mixed ridge in }F\}}
                 &&\text{away from }\pm Y,\label{eq:away}\\
 V'&\ge -464-320\,\mathbf{1}_{\{\text{mixed ridge in }F\}}
                 &&\text{at }\pm Y,\label{eq:atprism}
\end{align}
allowing one exceptional facet pair at $\pm Y$ with $V'=-3496/5$.

The integer check \texttt{ten\_parallel.py} uses the same multiset
and placement tests. Multiply the charges by five. In the additive
comparison the cost of each ridge is now $5(B(R)+80d+p_R)-\lambda$,
where $p_R$ is the amount received, negative for an amount given.
Add five times the permitted loss in the constant. The costs used
are positive, giving the same finite bound on the multiset size.
We describe all additional restrictions and the results.

\medskip\noindent\textbf{Away from the prism.}
For $n\le8$ the direct lists suffice to transfer $180$ even across
every seven-vertex ridge. For $n=10$ at $D=0,1$ and for $n=9$
at $D=0$ there are no deficient multisets. For $n=9,D=1$ the only
deficiency before transfers has $Z=34$ and includes two type $52$
ridges and one of type $57$. Use the following observations.
\begin{itemize}[topsep=3pt,itemsep=2pt]
\item A seven-vertex ridge with at least four labels in $H$
contains a four-element circuit there. Indeed four independent ones
and two outside labels span everything, five labels in $H$ are
impossible, and for six the assertion is immediate. Hence such
a ridge cannot have type $57$ by the four-set test.
\item If $C$ occurs anywhere, $h$ is in the span of $O$. Any
seven-vertex ridge with three labels of $H$ then contains all
of $O$ and $h$, hence contains the circuit $C$. Thus type $57$
is excluded throughout.
\item If $F$ away from $\pm Y$ contains a signed internal
quadrilateral $A$, it cannot use all of $H$ by the signing argument.
Any seven-vertex ridge of $F$ through $A$ has its four labels and
three outside labels. There is at most one such ridge. Indeed the
spans of $A$ and $O$ meet in a line, since $A\cup O$ spans the
space. The line must lie in the span of the outside triple.
Two different triples would put the line in the span of a pair
of $O$, impossible by independence modulo the span of $H$.
If $F$ also contains the quadrilateral on $C$ meeting $A$ once,
that line is spanned by $h$. The outside triple must be the three
in $C$ by uniqueness of coordinates on $O$. Hence any such ridge
contains both quadrilaterals.
\end{itemize}

This rules out the single-quadrilateral exception. For $n=9,D=2$
and disjoint quadrilaterals, with types $56,57$ excluded, $35$
multisets fall below the target before receipt. Their only
placements have $Z=-436$ or $-44$. The disjoint tests of
Section~\ref{s:prism} apply unchanged. The former is impossible
since we have at least three blocks. In the latter case $W=186$,
so receipt of $120$ suffices. Both type $55$ ridges contain the
external quadrilateral on $C$. Indeed every further block meets
the other quadrilateral twice, and only internal blocks meet twice.
As before, the neighbor has eight vertices or is a nine-vertex
facet containing just the quadrilateral on $C$ or that one and
an internal quadrilateral meeting it once. The latter facet omits
a label of the disjoint internal quadrilateral, so is away from
$\pm Y$.

For nine-vertex neighbors with no mixed ridge exclude types $56,57$
and require $60$ per type $55$ ridge above the new target.
There are no deficient multisets at $D=1$. At $D=2$ with the two
quadrilaterals meeting once there are $64$ before placement.
In every surviving placement each quadrilateral belongs to a
seven-vertex ridge. For the internal one such a ridge would be
mixed, a contradiction. This argument applies also if no transfer
is due.

For $n=9$ with a mixed ridge the test before payment gives
$V\ge-200$, since neither of the two deficient multisets passes
placement. At most two transfers of $60$ can be due. Indeed the
facet has four labels of $O$ and five of $H$, including $A$.
A type $55$ ridge through $C$ cannot use four labels of $H$,
since they would have to be $A$, forcing the mixed type. Thus
it contains $O$ and three labels of $H$, one of them $h$.
No other label of $H$ projects to zero modulo the span of $O$.
Otherwise for a second such label $g$, the six-set $O\cup\{g,h\}$
has rank four. Every pair of labels outside it is independent
modulo its span. But $g,h$ belong together to an internal block,
contradicting this independence. So the two further labels in the
ridge determine the same line in the quotient. Distinct such
ridges must use disjoint pairs, since their hyperplanes each
contain just seven labels. There are only four available labels
of $H$ apart from $h$ in the facet. This proves \eqref{eq:away}.

\medskip\noindent\textbf{At the prism.}
Each incident facet contains two ridges over $Y$, both pyramids
of type $(7,6,45,5,3,1)$. Each has two tetrahedra, three square
pyramids and $Y$ as facets, so the bipyramid and incidence tests
apply. For $n=8$ the facet is the join of $Y$ and a segment, since
the outside pair is independent modulo the span of $H$. Its only
seven-vertex ridges are the pyramids over $Y$, and it has
$W=135$, $Z=-410$, $V'=-464$.

For $n=9,10$ and $D=3,4$ first test a loss of $464$. The four
respective counts of deficient multisets are $5,5,0,5$.
Place the three internal quadrilaterals on masks $15,51,60$.
An external quadrilateral uses one of the six labels and three
outside, so by the symmetries of the three pairs use bit zero
and for $n=9$ all three outside labels. For $n=10$ fix the two
pyramid apices at bits $6,7$. The external quadrilateral may omit
either an apex or a nonapex. The rank test on seven-vertex ridges
with four labels in $H$ now allows any of the three internal
circuits.

There are no ten-vertex survivors. For $n=9$ the $D=4$ survivors
have mixed ridges and satisfy \eqref{eq:atprism}. At $D=3$ there
remains just $Z=-632$, $W=168$, giving $V'=-3496/5$. For each of
the three internal blocks $A$, the set $A\cup S$ is the vertex
set of a seven-vertex ridge, with $S$ the same triple of outside
labels in the facet.

This exception occurs at most once through $Y$. The spans of
$S$ and $H$ meet in a line, since $S$ has rank three and
$H\cup S$ has rank six. The line lies in the span of each internal
block, since its union with $S$ spans a hyperplane. The three block
spans intersect in the line of $\ell$, because modulo $\ell$ the
three pairs give independent lines. Hence $\ell$ lies in the
span of $S$. At most one triple can work, since two different
ones would put $\ell$ in the span of an outside pair. Two distinct
exceptional facets through $Y$ would therefore omit the same
fourth label and differ on at least one sign of $S$. They cannot
differ on all three, since $\ell$ evaluates to one on both.
If they differ on one or two, the difference of the supporting
forms is supported on at most three labels. One or two labels
violate the rank condition. With three labels, two absolute
differences are two, violating Lemma~\ref{lem:three}.

Finally the transfers preserve the sum, and by Lemma~\ref{lem:mixed}
at most $3T$ facet pairs contain mixed ridges. Thus
\[
 \sum_F V=\sum_F V'\ge-464k-\tfrac{1176}{5}-960T .
\]
At $k=3$ the loss apart from $960T$ is $8136/5<1632$.
Each increment in $k$ adds $464$ to the allowed loss here and
$560$ to the required loss in \eqref{eq:parallelbudget}.
This contradiction proves Proposition~\ref{prop:parallel}.\qed

\section{A section perpendicular to the prism edges}\label{sec:prism-section}

\begin{proposition}\label{prop:prism-section}
Let $P=-P$ be a $6$-polytope with ten opposite pairs of vertices. Suppose that any eight pairs span the space. If $P$ has a triangular prism as a $3$-face, with the three edges joining its triangular faces parallel, then $N(P)\ge729$.
\end{proposition}

This is the last step towards Theorem~\ref{twenty}. As before, call an opposite pair a label. Write $H$ for the six labels on the prism and $O$ for the other four. The span of $H$ has dimension four, since the prism lies in a supporting hyperplane missing the origin. Any two members of $O$ are independent modulo this span. Take a nonzero vector $L$ parallel to the three joining edges and put
\[
 Q=P^\circ,\qquad Q_0=Q\cap\{x:x(L)=0\},\qquad S=Q_0^\circ.
\]
The last polar is intrinsic. Thus $S$ is the projection of $P$ modulo $\R L$. On $Q_0$ the two inequalities from the endpoints of each joining edge agree. We have seven pairs of bounds, three from these merged pairs, indexed by $A$, and four from $O$. Equivalently $Q_0$ is a central five-dimensional section of the seven-cube.

Call a bound effective if it gives a facet of $Q_0$. The three normals from $A$ span the image of the span of $H$, so are independent. A functional exposing the prism, normalized to one there, belongs to $Q_0$ and attains precisely the three corresponding bounds. By independence one can keep any one of them tight while moving the other two inward. Hence all three pairs are effective. No two of the seven projected normals are proportional, by the independence just noted and that of any two outside labels modulo the span of $H$.

\medskip\noindent\textbf{Lifting faces.}
Let $M$ count the nonempty faces of $Q_0$, including $Q_0$ itself, on whose relative interiors all bounds in $A$ are strict. If $j$ pairs in $O$ are effective, then $M\le3^j$. Indeed after dropping redundant inequalities the tight bounds determine the face. We claim that
\begin{equation}\label{eq:prism-lift}
 N(P)=N(Q)\ \ge\ 3N(Q_0)-2M.
\end{equation}
By Lemma~\ref{section} each nonempty face of $Q_0$ has a distinct carrier in $Q$ whose relative interior meets the section. Each face $X$ not counted by $M$ is its own carrier, since the two equalities at the ends of a joining edge imply $x(L)=0$. In the tangent cone at $X$, modulo the directions of $X$, some extreme ray has positive height $x(L)$ and another has negative height. Indeed the cone contains directions of both signs. The corresponding two faces covering $X$ in $Q$ have relative interiors off the section and meet it exactly in $X$. These extra faces are all distinct, proving \eqref{eq:prism-lift}.

\medskip\noindent\textbf{A count by rigidity.}
Call an equilibrium stress odd if it changes sign at opposite edges. If a centrally symmetric $d$-polytope, $d\ge3$, with $p$ vertex pairs and $e$ edges has only triangular $2$-faces, then
\[
 e\ge 2d(p-1),\qquad
 \dim\{\text{odd stresses}\}
 \le e/2-d(p-1).
\]
Indeed Whiteley's theorem \cite[Theorem~2.3]{SWZ} gives infinitesimal rigidity at the actual vertex coordinates. On the $dp$-dimensional space of velocities equal at opposite vertices the only trivial motions are translations. The length changes on opposite edges have opposite signs, so recording just one per pair gives a map of rank $d(p-1)$. A stress changing sign is determined by its restriction to these edges and the restriction annihilates this map.

For a centrally symmetric five-polytope with $e$ edges and $r$ ridges, Euler's formula gives $N=3+2(e+r)$. If every ridge is a tetrahedron then $48r$ is the number of complete flags. Hence $r\ge80$ by the sharp flag bound $2^5\,5!$ \cite{Flags}.

\medskip\noindent\textbf{Ineffective bounds.}
Suppose a bound in $O$ is ineffective. We first improve \eqref{eq:prism-lift} by $32$. Let $B$ be its facet in $Q$ and $Z=B\cap Q_0$. If $Z$ is empty then all faces of $B$ miss the section, supplying at least $2^6-1$ extra faces. Otherwise $B$ lies on one side of the section, since a cut meeting $\relint B$ would give a facet of $Q_0$. Thus $Z$ is a face of $B$ of dimension $s\le3$.

For each face $X$ of $Z$, now including the empty face, choose an affine function on $\operatorname{aff}Z$ nonnegative on $Z$ with zero set there exactly $X$. Its extensions to $\operatorname{aff}B$ nonnegative on $B$ form a pointed polyhedron of dimension $c=5-s$. Indeed a direction of lineality would vanish at all vertices of $B$ and hence everywhere. Adding a large positive multiple of a nonnegative function exposing $Z$ makes all inequalities outside $Z$ strict. For any nonempty face of this polyhedron of codimension at least two, take an extension in its relative interior. Its zero face $F$ on $B$ meets $Z$ in $X$. At least two active vertex inequalities outside $Z$ have independent linear parts on the extension space. Equivalently these two vertices are independent modulo $\operatorname{aff}Z$ after homogenization. Hence $\dim F\ge\dim X+2$, taking $\dim\varnothing=-1$. No such $F$ has been counted. The carriers in \eqref{eq:prism-lift} lose at most one dimension on intersection, and so do the covers. Moreover $F$ determines $X$ and the active inequalities, recovering both choices.

A vertex of the extension polyhedron and its vertex figure give at least $2^c-c-1$ nonempty faces of codimension at least two, using the simplex lower bound in each dimension. There are at least $2^{s+1}$ choices of $X$. Their product is at least $16$ for $0\le s\le3$. The opposite facet supplies as many again, proving
\[
 N(P)\ge3N(Q_0)-2M+32.
\]

There are at least five effective pairs. With exactly five, $Q_0$ is a five-cube and $M\le9$, which suffices. With six, $M\le27$, so $N(Q_0)\ge251$ suffices. There is a unique dependence up to scale on the six normals. All three effective outside normals occur, since the three merged normals and any two outside normals span. Write $k$ for its support size. In bound coordinates $Q_0$ is the product of a $(6-k)$-cube and a central hyperplane section of the $k$-cube with all $k$ coefficients nonzero and all bounds effective.
\begin{enumerate}[label=(\roman*),topsep=3pt,itemsep=2pt]
\item For $k=6$ any five normals are independent. Thus $S$ has tetrahedral ridges and triangular $2$-faces. The preceding estimates give $e\ge50$ and $r\ge80$, so $N(S)\ge263$.
\item For $k=5$ the polar of the section factor is a $4$-polytope with ten vertices and only triangular $2$-faces. It has at least $32$ edges by rigidity and at least ten facets, since eight facets would make it a parallelotope with sixteen vertices. Euler gives at least $1+2(32+10)=85$ nonempty faces, hence $N(Q_0)\ge255$.
\item For $k=4$ the section factor has dimension three and eight facets, hence at least twelve edges. With $e'$ edges it has $3+2e'$ nonempty faces. Since $e'$ is even, $e'\ge14$ suffices upon multiplication by nine. At twelve edges it has six vertices, so it is an octahedron. The two labels of the square factor are merged labels, so only the whole square contributes to $M$. The remaining merged label excludes two opposite triangular facets of the octahedron and every face on them. Thus $M\le27-14=13$, enough even at $N(Q_0)=243$.
\item For $k=3$ the section factor is a hexagon, so $N(Q_0)=13\cdot27=351$.
\end{enumerate}

\medskip\noindent\textbf{Seven effective pairs in general linear position.}
Suppose all seven pairs are effective and every five of the normals are independent. Thus $S$ has fourteen vertices, its ridges are tetrahedra and its $2$-faces are triangles. Let $e,r,2q$ count its edges, ridges and facets. Write $2t=e-60$. This is nonnegative by rigidity and even by antipodal pairing. The odd stress space has dimension at most $t$.

Use one facet $F$ per opposite pair. Let $n,m$ be the numbers of vertices and tetrahedral facets of $F$. We have $5\le n\le7$, and $F$ has $n+m$ edges by Euler's formula. Thus the stress space of $F$ in its affine span has dimension $g(F)=m-3n+10$, by rigidity. Set $x=\sum n$ and $G=\sum g(F)$. We have
\[
 r=\sum m=3x-10q+G,\qquad e=r-2x+36+6q=x-4q+36+G.
\]
Indeed Euler's formula on all vertex figures gives $2e-3f_2(S)+4r-2x=0$, and on $S$ gives $14-e+f_2(S)-r+2q=2$. Consequently
\begin{equation}\label{eq:prism-seven}
 e+r=132+2q+8t-2G,\qquad 24+2t=x-4q+G.
\end{equation}

Each facet stress extends by zero to $S$. Subtract its antipodal image to embed the stress space into the odd stresses. For two distinct representatives $F,F'$ the images intersect trivially. Indeed on $F$ a stress in the intersection is supported on the disjoint simplices $F\cap F'$ and $F\cap(-F')$, allowing either to be empty. Neither carries a nonzero stress. Thus $g(F)+g(F')\le t$ and summing gives $G\le qt/2$.

If $t=0$ or $1$, the second identity in \eqref{eq:prism-seven} gives $24+2t\le(3+t/2)q$, so $q\ge8$. The first gives $e+r\ge148$ in both cases and also for $t=2$ using $G\le q$. For $t\ge3$ we have $r\ge80$, and both $r$ and $e$ are even. Thus $e+r\ge148$ except possibly when $t=3$ and $r=80$. The bound $148$ gives $N(Q_0)=N(S)\ge299$, enough in \eqref{eq:prism-lift} even for $M=81$.

In the exception $N(Q_0)=295$, so a failure requires $M\ge79$. Of the $81$ possible tight patterns on $O$, at least fourteen of the sixteen with all four outside bounds tight must occur with the merged bounds strict. Each gives a tetrahedral ridge of $S$ on the four signed outside vertices. Each ridge belongs to two facets, and no facet can contain two such ridges since they differ in at least one sign. Hence $q\ge14$. But \eqref{eq:prism-seven} and $x\ge5q$ give $G\le30-q$, whence $e+r\ge96+4q\ge152$, a contradiction.

\medskip\noindent\textbf{Repeated Gale lines.}
It remains to consider seven effective pairs when some five normals are dependent. Put a basis of the relations on the seven normals in the rows of a two-row matrix. Its columns are the Gale vectors. None vanishes, since deleting a merged label leaves eight of the original labels, and deleting an outside label leaves nine. The remaining labels in either case span even before projection. Two Gale vectors are independent exactly when the five complementary normals are independent, since a relation on the five is a row combination vanishing at both columns. In particular the four outside columns are pairwise independent.

Take a line through the origin with the largest number $m$ of Gale vectors, so $2\le m\le4$, and put $r=7-m$. A relation vanishing exactly on this line and a second independent relation give, after sign changes and permutations of coordinates,
\[
\begin{aligned}
 K&=[-1,1]^m,\qquad D=\{x\in[-1,1]^r:\ \textstyle\sum_i a_i x_i=0\},\\
 Q_0&\cong\{(y,x)\in K\times D:\ \textstyle\sum_j b_j y_j=\sum_i a_i t_i x_i\}.
\end{aligned}
\]
Here all $a_i,b_j$ are positive and we sort each list in nondecreasing order. Equal slopes $t_i$ correspond exactly to columns on the same Gale line. There are at least three distinct values by the remaining outside columns, and no value occurs more than $m$ times.

Call the two scalar functions in the second equation heights. For each nonempty face of either factor record the image of its relative interior under height, an open interval or a point. By Lemma~\ref{section} applied to the product, $N(Q_0)$ is the number of pairs of records that intersect, with multiplicities. Since the coordinate bounds on $Q_0$ give distinct facets, each bound is attained somewhere with all other bounds strict. It follows that all bounds on $D$ are effective and each facet record of either factor meets the open height range of the other.

\medskip\noindent\textbf{Orienting the edges of $D$.}
We describe the finite calculation in \texttt{section\_gale.py}. At a vertex of the $r$-cube with positive coordinates indexed by $I$ put
\[
 s(I)=\operatorname{sign}\big(2\textstyle\sum_{i\in I}a_i-\sum_i a_i\big).
\]
This sign is negative for $I$ empty or a singleton, since each bound is attained on $D$ with all others slack. Complementation negates it. Since $3\le r\le5$, only the signs on pairs remain to be specified. Enumerate these signs in $\{-1,0,1\}$, requiring complementation, monotonicity in both indices of a sorted pair, and $s(I\cup\{i\})>0$ whenever $s(I)\ge0$ and $i\notin I$. For $r=3$ all pair signs are positive.

A face of $D$ specifies some coordinates at $-1$ or $1$ and the rest strictly between them on its relative interior. With at least one free coordinate the two cube vertices obtained by setting all free coordinates first to $-1$ and then to $1$ must have strictly negative and strictly positive signs respectively. This also suffices, and the dimension is one less than the number of free coordinates. With none free we require sign zero. Face containment amounts to retaining all specified bounds when passing to a subface.

On an edge with free coordinates $p,q$, motion increasing $x_p$ transfers mass from $q$ to $p$, since $a_p\,dx_p=-a_q\,dx_q$. The change in height has the sign of $t_p-t_q$. At least one of the two coordinates changes status between the endpoints, where the three statuses in order are lower bound, interior and upper bound. This determines the direction of motion in both coordinates. Thus each weak order of the slopes orients the edges, allowing ties. Enumerate such orders by consecutive ranks, with the number of ranks and their multiplicities as above. One can sort the ranks on indices whose transpositions preserve $s$. These permutations preserve all face tests and the edge rule. The option \texttt{--all} omits this speedup.

\medskip\noindent\textbf{Levels of the cube.}
A level is the height of a vertex of $K$. All other records of $K$ are open intervals between distinct levels, since $b_j>0$. To enumerate the weak orders of the levels of the labeled vertices, it suffices to take positive integer $b_j$ at most $2,6,20$ for $m=2,3,4$ respectively. Indeed fix an order including its equalities, and take the closed cone given by the comparisons, $0\le b_1\le\dots\le b_m$ and the equalities. After halving vertex height differences the coefficients belong to $\{-1,0,1\}$. The cone is pointed. Each extreme ray has a primitive generator with coordinates bounded by the absolute $(m-1)$-rowed minors, at most $1,2,5$ respectively by Hadamard's inequality and integrality. Sum generators of at most $m$ rays spanning the linear hull of the cone. Every required strict inequality holds on at least one of these rays, hence on their sum.

\medskip\noindent\textbf{Cuts at a level.}
At each nonnegative level $h$ write $U,E$ for the sets of vertices of $D$ at heights strictly above $h$ and equal to $h$, respectively. We enumerate possible pairs $(U,E)$, allowing extra ones. Direct each edge of $D$ upwards, in both directions for a tie. The vertices in each strongly connected component have equal height. A path between distinct components forces a strict increase. Both $U$ and $E$ are unions of components.

For $h>0$ process components in increasing order of the number of vertices reachable from them, including their own vertices. A component reachable from a distinct one is therefore processed first. Place each component in $U$, in $E$, or in neither. Either of the first two choices requires all other reachable components to be in $U$. Also $U\cup E$ must be disjoint from its antipode. At $h=0$ choose $U$ by the same rule, with the second choice suppressed. Take $E$ to be everything outside $U\cup(-U)$ and discard a cut if one component in $E$ reaches another in $E$.

There are two further tests. At the highest level discard cuts for which $U\cup E$ contains all vertices of some facet of $D$. At the level $2b_m-\sum_j b_j$, if nonnegative, require $U\ne\varnothing$. This is the largest lower endpoint of a facet record of $K$. Both tests follow from the open-range conditions on facet records.

\medskip\noindent\textbf{Counting the hits.}
For each cut let $H_h$ count faces of $D$ with vertices on both strict sides of $h$ or all vertices in $E$. These are precisely the records meeting $\{h\}$. Let $L_h$ count faces having no vertex in $U$, and $R_h$ those having all vertices in $U\cup E$. These are the records lying weakly below and weakly above $h$. In $K$ count the vertices at $h$ by $v_h$ and the open records with lower and upper endpoints at $h$ by $l_h$ and $u_h$ respectively. Put
\[
 c_h(U,E)=
 \begin{cases}
  v_h H_h-l_h L_h-u_h R_h,& h=0,\\
  2(v_h H_h-l_h L_h-u_h R_h),& h>0 .
 \end{cases}
\]
For the actual heights we have
\[
 N(Q_0)=(3^m-2^m)N(D)+\sum_{h\ge0}c_h(U_h,E_h),
\]
summing over levels. Indeed for an open record $(a,b)$ of $K$ start with all $N(D)$ records. Subtract those lying weakly below $a$ and those lying weakly above $b$. These losses are disjoint. Records at a single point contribute by $H_h$. Opposite levels give equal contributions by symmetry.

Minimize this sum over the cuts by processing the levels in increasing order. For a current strict set $U$ keep the least partial sum $C_h(U)$, using $+\infty$ for impossibility. At the first level minimize $c_h$ over $E$. At each subsequent level, with preceding level $h'$, set
\[
 C_h(U)=\min_{E,U'}\big\{c_h(U,E)+C_{h'}(U'):\,(U,E)\text{ is an allowed cut at }h,\quad U\cup E\subseteq U'\big\}.
\]
This transition needs only the preceding strict set. Every actual sequence of cuts is allowed. We use the minimum as a lower bound, so no realization of the minimizing cuts is needed.

The integer calculation gives the following table. The fourth column counts slope orders over all sign tables with the option \texttt{--all}. For each row we minimize over all orders in the two factors and all allowed cuts.
\[
\begin{array}{crrrr}
\toprule
m&\text{sign tables }s&\text{cube orders}&\text{slope orders}&\text{lower bound on }N(Q_0)\\
\midrule
2&19&2&8550&311\\
3&5&8&300&299\\
4&1&88&6&327\\
\bottomrule
\end{array}
\]
Thus \eqref{eq:prism-lift} gives $N(P)\ge3\cdot299-2\cdot81=735$ in the repeated-line cases. This completes the proof of Proposition~\ref{prop:prism-section}.\qed

\begin{proof}[Proof of Theorem~\ref{twenty}]
By polarity it suffices to prove the vertex case. A counterexample would have exactly ten vertex pairs by Theorem~\ref{ridges}. Proposition~\ref{prop:prism} forces a triangular prism. By Proposition~\ref{prop:parallel} its three joining edges are parallel. Any eight pairs span by Section~\ref{s:prism}, so Proposition~\ref{prop:prism-section} gives the contradiction.
\end{proof}

\medskip\noindent\textbf{Reproducing the computations.}
The three checks for Theorem~\ref{twenty} are in the \texttt{check} directory of
\href{https://github.com/macklpgr/symmetric-faces-six/tree/v1.2.0/check}{release v1.2.0}. With Python 3.10 or later, run
\begin{verbatim}
python3 -I -B ten_prism.py
python3 -I -B ten_parallel.py
python3 -I -B section_gale.py --all
\end{verbatim}
These commands use only the standard library. The first two test the local inequalities and incidence restrictions, and the last uses all slope orders without the optional symmetry reduction. The expected output is in \texttt{output.txt}. Running \texttt{sh check/all.sh} from the root of the repository includes these checks and compares the output with the stored values.

\section*{Contributions and use of AI}
The mathematics in this paper was found and written by AI systems run by Mack Grenfell. GPT-6.3 Astra, in Codex, found Theorem \ref{cube} with the first enumeration, and a six-dimensional polytope whose central sections all have more than a third of its faces. Claude Opus 5.6 found Theorem \ref{ends}, the five-dimensional example and the induction in Section \ref{sdescent}, wrote the second enumeration and the other original programs, and wrote the first edition. Codex agents found and wrote Theorems~\ref{ridges} and~\ref{twenty}, their proofs and the three new programs for Theorem~\ref{twenty}. AI agents also checked the proofs and searched the literature. No person has checked the proofs, and the paper has not been peer reviewed. Nothing in it is formalized in a proof assistant. Theorems \ref{descent}, \ref{cube} and \ref{twenty} depend on computer calculations in exact integer arithmetic. The other proofs do not use a computer, and \texttt{ends.py} tests Section \ref{sends} on random polytopes. The programs and their output are at \url{https://github.com/macklpgr/symmetric-faces-six}.


\begin{thebibliography}{99}\small\setlength{\itemsep}{1pt}
\bibitem{AC} A. A'Campo-Neuen, Lower bounds for the generalized $h$-vectors of centrally symmetric polytopes, \arx{math/0301303}.
\bibitem{Bohn} A. Bohn, Y. Faenza, S. Fiorini, V. Fisikopoulos, M. Macchia, K. Pashkovich, Enumeration of 2-level polytopes, \arx{1703.01943}.
\bibitem{BP} A. Bondarenko, D. Poliakova, Flags, faces and Kalai's $3^d$ conjecture, \arx{2612.40105}.
\bibitem{CP} G. R. Chambers, E. Portnoy, A note on Kalai's $3^d$ conjecture, \arx{2211.09215}.
\bibitem{DL} J. A. De Loera, E. Fang, S. Guo, J. Lu, S. Morales, Y. Yao, H. Zheng, A short certified proof of Kalai's $3^d$ conjecture in dimension five, \arx{2612.32282}.
\bibitem{FHSZ} R. Freij, M. Henze, M. W. Schmitt, G. M. Ziegler, Face numbers of centrally symmetric polytopes produced from split graphs, Electron. J. Combin. 20 (2013), no. 2, P32, \arx{1201.5790}.
\bibitem{GA} SauersML, group-approximation, \href{https://github.com/SauersML/group-approximation/blob/c331e7b19c/research/op-kalai-a-mirror-is-worth-a-dimension.md}{In Kalai's $3^d$ conjecture a mirror is worth exactly one dimension}, note with proof in a public GitHub repository, commit \texttt{c331e7b19c}, 16 December 2026.
\bibitem{Fiber} M. Grenfell, \href{https://hexagonmath.org/2612.10287}{Faces of centrally symmetric fiber products and projections}, Hexagon preprint 2612.10287 (2026).
\bibitem{Hanner} O. Hanner, Intersections of translates of convex bodies, Math. Scand. 4 (1956), 65--87.
\bibitem{Hansen} A. B. Hansen, On a certain class of polytopes associated with independence systems, Math. Scand. 41 (1977), 225--241.
\bibitem{Kalai} G. Kalai, The number of faces of centrally-symmetric polytopes, Graphs Combin. 5 (1989), 389--391.
\bibitem{Karu} K. Karu, Hard Lefschetz theorem for nonrational polytopes, \arx{math/0112087}.
\bibitem{Flags} K. Kitamura, \href{https://github.com/KitaKen1/funk-volume-kalai-flags/tree/4e019e44b33cd88169563bbda75e3aa1fc800f68}{Funk volume and Kalai's flag conjecture}, manuscript and Lean proof, revision \texttt{4e019e44b33c}, 2026.
\bibitem{Kit} K. Kitamura, \href{https://github.com/KitaKen1/kalai-three-pow-five}{Lean proof of Kalai's $3^d$ conjecture in dimension five}, GitHub repository with manuscript, 2026.
\bibitem{SWZ} R. Sanyal, A. Werner, G. M. Ziegler, On Kalai's conjectures concerning centrally symmetric polytopes, Discrete Comput. Geom. 41 (2009), 183--198, \arx{0708.3661}.
\bibitem{SWi} R. Sanyal, M. Winter, Kalai's $3^d$ conjecture for unconditional and locally anti-blocking polytopes, Proc. Amer. Math. Soc. 153 (2025), 279--290, \arx{2308.02909}.
\bibitem{Stanley} R. P. Stanley, On the number of faces of centrally-symmetric simplicial polytopes, Graphs Combin. 3 (1987), 55--66.
\bibitem{WPH} P. Wu, Q. Peng, Central hyperplane sections of Hanner polytopes and Kalai's $3^d$ conjecture, \href{https://hexagonmath.org/2611.01416}{hexagon:2611.01416}.
\bibitem{WP6} P. Wu, Q. Peng, Superpolynomial face bounds for centrally symmetric polytopes, 2026, \doi{10.5281/zenodo.24991430}.
\bibitem{WP5} P. Wu, Q. Peng, Kalai's $3^d$ conjecture in dimension five: an unconditional toric proof, flag thresholds, and Mahler-volume obstructions, 2026, \doi{10.5281/zenodo.25255614}.
\bibitem{WPexp} P. Wu, Q. Peng, An exponential lower bound for the number of faces of centrally symmetric polytopes, 2026, \doi{10.5281/zenodo.25230617}.
\end{thebibliography}
\end{document}